\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage[left=22.5mm,right=22.5mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\DavisNote}[2]{\href{https://itsdavis.com/solved-conjectures/results/erdos-1033-triangle-degree-sums/#1/}{#2}}

\allowdisplaybreaks[1]

\hypersetup{
  pdftitle={Degree sums on cycles of prescribed length above Mantel's threshold},
  pdfauthor={Zhen Liu, Chuanshu Wu, Caihong Yang},
  pdfsubject={Extremal graph theory and degree sums on cycles},
  pdfkeywords={cycles, degree sums, extremal graphs, Mantel's theorem, stability}
}
\title{Degree sums on cycles of prescribed length\\above Mantel's threshold}
\author{
Zhen Liu\thanks{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China. Email: 1552580575@qq.com}
~~~
Chuanshu Wu\thanks{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China. Email: cswu97@126.com}
~~~
Caihong Yang\thanks{School of Mathematics and Physics, China University of Geosciences, Wuhan, China. Research supported by the Scientific Research Funds at China University of Geosciences (Wuhan) (Project No.~2026039). Email: yangch@cug.edu.cn (Corresponding author)}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Caccetta, Erd\H{o}s and Vijayan asked for the largest degree sum
$f(n,r)$ guaranteed on a cycle of length $r$ in an $n$-vertex graph
with $m_n=\lfloor n^2/4\rfloor+1$ edges. We determine $f(n,r)$ for
every fixed $r\ge4$ and all sufficiently large $n$. For even $r$
the answer is $rn/2+2$, except that $f(n,4)=2n+1$ for odd $n$.
For odd $r\ge5$ put $D=r(r+1)$, $X=\lceil n\sqrt D\rceil$ and
$d=\operatorname{dist}((2r+1)X,D\mathbb Z)$. Then
\[
 f(n,r)=\left\lceil\sqrt{4Dm_n+d^2}\right\rceil-\frac{r+1}{2}n .
\]
Thus $f(n,r)$ is either $X-(r+1)n/2$ or one more. The larger value
occurs at $c_r\log N+O_r(1)$ orders up to $N$, for an explicit
$c_r>0$. We characterise the extremal graphs for four-cycles at
odd orders. For odd $r\ge5$ we give an exact criterion for a
two-part construction to yield all extremal graphs. The orders
satisfying this criterion have natural density $\sqrt{r(r+1)}-r$.
The proof uses a stability theorem for weighted graphs with
bounded degree sums on closed walks.
\end{abstract}

\smallskip
\noindent{\small\textit{Keywords.} Cycles, degree sums, extremal graphs, Mantel's theorem, stability.\par}
\noindent{\small\textit{Mathematics Subject Classification (2020).} 05C35, 05C38, 05C07.\par}

\section{Introduction}

How large a degree sum must occur on a cycle of prescribed length
when a graph has just enough edges to force a triangle?
By Mantel's theorem~\cite{Mantel}, the least number of edges that
forces a triangle on $n\ge3$ vertices is
\[
                         m_n=\lfloor n^2/4\rfloor+1 .
\]
We consider finite simple graphs. Write $e(G)=|E(G)|$ and let
$d_G(v)$ be the degree of $v$ in $G$. For $3\le r\le n$ put
\[
 D_r(G)=\max_{\substack{C\subseteq G\\ C\cong C_r}}
             \sum_{v\in V(C)}d_G(v),\qquad
 f(n,r)=\min_{\substack{|V(G)|=n\\ e(G)=m_n}}D_r(G).
\]
A cycle may have chords. We set $D_r(G)=0$ when $G$ contains no
$r$-cycle. Deleting edges cannot increase $D_r(G)$, so requiring
$e(G)\ge m_n$ gives the same minimum. We call a graph of order $n$
and size $m_n$ attaining this minimum \emph{extremal} for length $r$.

\begin{problem}[Caccetta, Erd\H{o}s and Vijayan]\label{prob:cev}
Determine $f(n,r)$.
\end{problem}
This problem appeared in 1988~\cite[p.~25, Problem~1]{CEV}
and again in 1989~\cite[p.~221, Problem~1]{CEV89}.

At the threshold $m_n$, Bollob\'as~\cite[p.~150]{Bollobas} proved
that every cycle length from $3$ to $\lfloor(n+3)/2\rfloor$ occurs.
For each such length, Caccetta and Vijayan~\cite{CV87} found a cycle
whose vertices all have degree greater than $n/4$ in $G$ (see
also~\cite[Remark~3]{CEV}). They also studied long cycles in
subgraphs induced by vertices of high degree~\cite{CV}.
For $3\le r\le\lfloor n/6\rfloor+2$, Caccetta, Erd\H{o}s and
Vijayan~\cite[Theorem~4]{CEV} raised the individual degree guarantee
to $\lceil(n+1)/3\rceil$. This is best possible for individual
degrees and gives
\[
 f(n,r)\ge r\left\lceil\frac{n+1}{3}\right\rceil>nr/3 .
\]
For the sum, a large degree can compensate for a small one.

\paragraph{Related problems.}
Erd\H{o}s and Laskar~\cite{EL} used degree sums on triangles to
study the size of chordal subgraphs. Fan~\cite{Fan} considered the
triangle problem for graphs of given order and size. For cliques,
Bollob\'as and Nikiforov~\cite{BN} proved that a graph with at least
as many edges as the balanced complete $s$-partite graph on the same
$n$ vertices contains an $s$-clique of degree sum at least
$2s e(G)/n$, for $2\le s\le n$.

Recent work on triangles at Mantel's threshold gives
\[
 f(n,3)=c_\triangle n+O(1),\qquad
 c_\triangle=1.463877226961\ldots .
\]
The construction, a blow-up of two triangles sharing a vertex,
was proposed by rickyc and ChatGPT and optimised by Cames van
Batenburg~\cite{CvB}. The matching lower bound appears in the
online research notes of the Solved Conjectures project~\cite{Davis}.
See also White's formalisation~\cite{White}. Since
$c_\triangle<\sqrt{12}-2$, the odd-cycle formula below cannot
extend to $r=3$. Our proofs do not assume the triangle estimate.

At the same threshold, Grzesik, Hu and Volec~\cite{GHV} studied
the minimum number of edges that lie on an $r$-cycle. They determined
this minimum asymptotically for $r=5$ and exactly for each fixed odd
$r\ge7$ and all sufficiently large $n$. Li, Feng and Peng~\cite{LFP}
studied edges in triangles under a spectral hypothesis.

\subsection{Main results}

We solve Problem~\ref{prob:cev} for each fixed $r\ge4$ and all
sufficiently large $n$. In this range, every graph of order $n$ and
size exactly $m_n$ contains an $r$-cycle of degree sum greater than
$2rm_n/n$ if $r$ is even. For odd $r$, some such graphs have degree
sum less than $2rm_n/n$ on every $r$-cycle.

\begin{theorem}[Even cycles]\label{thm:even}
For each fixed integer $k\ge2$ and all sufficiently large $n$,
\[
 f(n,2k)=
 \begin{cases}
 2n+1&\text{if }k=2\text{ and }n\text{ is odd},\\
 kn+2&\text{otherwise}.
 \end{cases}
\]
When $k=2$ and $n$ is odd, a graph $G$ of order $n$ and size $m_n$ is
extremal if and only if $\Delta(G)=(n+1)/2$ and the vertices of
maximum degree induce a $C_4$-free graph.
\end{theorem}

Adding an edge to a balanced complete bipartite graph gives the
upper bound $kn+2$. The exceptional construction for four-cycles
appears in Lemma~\ref{lem:odd-upper}.

For odd $r=2k+1\ge5$, an $r$-cycle meets an independent set in at
most $k$ vertices. Start with $K_{n-b,b}$, where $b>n/2$, and add
edges inside the larger part until the graph has $m_n$ edges.
Choose the internal degrees to differ by at most one. Near the
optimal value of $b$, the vertices of the independent part have
degree $b$ and all other degrees are smaller. Thus the degree sum
on any $r$-cycle is at most $kb$ plus $k+1$ times the largest
degree in the other part. Minimising this bound gives the exact value.

To state the result, put
\begin{equation}\label{eq:const}
 D_0=r(r+1),\qquad y=\sqrt{D_0}-(k+1),\qquad
 t_n=\lceil yn\rceil,\qquad X_n=\lceil n\sqrt{D_0}\rceil .
\end{equation}
Thus $X_n=t_n+(k+1)n$. For each integer $q$ write
\[
 d(q)=\operatorname{dist}\big((2r+1)q,D_0\mathbb Z\big),\qquad d_n=d(X_n).
\]
Equivalently, if $s$ is the least nonnegative residue of $(2r+1)q$
modulo $D_0$, then $d(q)=\min\{s,D_0-s\}$.

\begin{theorem}[Odd cycles]\label{main}
For each fixed odd integer $r=2k+1\ge5$ and all sufficiently large $n$,
\begin{equation}\label{eq:onevalue}
 f(n,r)=\left\lceil\sqrt{4D_0m_n+d_n^2}\right\rceil-(k+1)n .
\end{equation}
Equivalently, with the minimum taken over integers,
\begin{equation}\label{eq:formula}
 f(n,r)=\min_{1\le b<n}
 \left\{rb+(k+1)\left\lceil\frac{2m_n}{b}\right\rceil\right\}-(k+1)n.
\end{equation}
\end{theorem}

Formula~\eqref{eq:onevalue} can be evaluated using integer arithmetic
alone. For a positive integer $M$ use
$\lceil\sqrt M\rceil=1+\lfloor\sqrt{M-1}\rfloor$.
The following form makes the effect of rounding explicit.

\begin{corollary}\label{cor:sharp}
For every fixed odd $r\ge5$ and all sufficiently large $n$,
\begin{equation}\label{eq:direct}
 f(n,r)=
 \begin{cases}
 t_n & \text{if }X_n^2-4D_0m_n\ge d_n^2,\\
 t_n+1 & \text{if }X_n^2-4D_0m_n<d_n^2.
 \end{cases}
\end{equation}
There is an explicit constant $c_r>0$ such that
\[
 \#\{n\in\mathbb Z:r\le n\le N,\ f(n,r)=t_n+1\}=c_r\log N+O_r(1).
\]
The limit inferior and limit superior of $f(n,r)-yn$ are $0$ and
$1$, respectively.
\end{corollary}

For example, take $r=5$ and define $a_j,b_j$ by
$a_j+b_j\sqrt{30}=(11+2\sqrt{30})^j$. For all sufficiently large $j$,
\[
 f(b_j,5)=a_j-3b_j+1,\qquad f(30b_j,5)=30a_j-90b_j .
\]
For every fixed odd $r\ge5$, each case of~\eqref{eq:direct}
occurs for infinitely many even orders, as shown in the proof of
Corollary~\ref{cor:sharp}. Appendix~\ref{app:count} gives
\[
 c_5=\frac{48}{\log(11+2\sqrt{30})},\qquad
 c_r\sim\frac{r^3}{24}\quad\text{as odd }r\to\infty.
\]

For odd $r\ge5$ the shortfall from $r$ times the average degree
is linear in $n$, since
\[
 \frac{2rm_n}{n}-f(n,r)
 =\big(r+1/2-\sqrt{r(r+1)}\big)n+O_r(1).
\]

Suppose $r=2k+1\ge5$ and $f(n,r)=t_n$. Theorem~\ref{thm:rigid}
determines exactly when every extremal graph admits a partition
$A,B$ with $A$ independent and
\[
 b=|B|\equiv-t_n\pmod{k+1},\qquad
 d_G(v)\le\frac{t_n-kb}{k+1}\quad\text{for all }v\in B.
\]
Whenever such a partition exists, it is unique. In fact $B$ is the
neighbourhood of any vertex of maximum degree.
Proposition~\ref{prop:realise} describes exactly which cross edges
may be absent and which degrees can occur on $B$. This description
covers all extremal graphs whenever $t_n-yn<\sqrt{D_0}-r$.
The orders with $f(n,r)=t_n$ at which it covers all extremal graphs
have natural density $\sqrt{D_0}-r$. Proposition~\ref{prop:partition-count}
also gives the logarithmic correction to the count.

\subsection{Outline of the proof}

For even cycles we give each vertex $v$ weight $d_G(v)-n/2$.
The total weight is $2$ or $3/2$. If every $2k$-cycle has weight
at most one, almost all weights concentrate near two opposite
values. In Section~\ref{sec:even} we close short paths to restrict
the edges among positive vertices. A count of the missing edges at
one vertex then rules out all but the exceptional four-cycle case.

For odd cycles, Sections~\ref{sec:oddsetup}--\ref{sec:local} reduce
the problem to a stability theorem for weighted graphs. We prove
that theorem in Sections~\ref{sec:structure}--\ref{sec:scalarOdd}.

\paragraph{From stability to an exact integer bound.}
Section~\ref{sec:oddsetup} gives the construction and the two
arithmetic tests, one for the value of $f(n,r)$ and one for the
structure of the extremal graphs. In Section~\ref{sec:transfer} we
transfer the weighted theorem to simple graphs by sampling.
Resampling one occurrence of a repeated index at a time relates
closed walks in the sample to simple cycles in the original graph.
A separate argument using $e(G)>n^2/4$ rules out concentration of a
positive proportion of the degrees near $n/2$.

At this point the size of each part is known only up to $o(n)$,
whereas the congruence depends on a single unit. In
Lemma~\ref{lem:local-bound} we reserve $k-1$ vertices of largest
degree in a subset of the larger part and choose one further edge
there. Completing these vertices to a cycle bounds both the number
of missing cross edges and the difference between the maximum and
mean degrees in the subset. When $E_n<0$ in the arithmetic
test of Theorem~\ref{thm:rigid}, the latter difference is less
than $1/2$. We can then find an edge whose ends both have maximum
degree in the subset. Counting vertices adjacent to the whole
opposite part leaves two possible congruences for the part size.
The sign of $E_n$ rules out one of them.

\paragraph{The weighted theorem.}
From the triangle argument in~\cite{Davis} we adapt finite
optimisation, the merging of minimum-degree vertices and a signed
edge count. We give the arguments in full. The main additional
difficulty is to control the positions of a closed walk that may
visit a vertex many times.

Perturbing the objective yields a stability statement as well as
a bound on the mean degree. A transfer of degree to a vertex of
minimum degree gives a test for an arbitrary list of vertices of
high average degree (Lemma~\ref{lem:rows}). On a single walk
attaining equality, more than half the pairs consisting of a list
entry and a walk position are adjacent. Applying this test to the
ends of two edges of maximum degree sum allows us to match their
ends by walks of length two. A forbidden closed walk of length five
then forces the edges of maximum degree sum to form a bipartite
graph (Proposition~\ref{prop:structure}).

The neighbourhoods of its two parts meet only at the minimum-degree
vertex. In Section~\ref{sec:longOdd} we replace arcs of a tight walk
by alternations along a single edge to bound the degrees of vertices
missed by both neighbourhoods. These bounds allow us to construct
a partition satisfying a signed inequality in Section~\ref{sec:cut}.
In Section~\ref{sec:scalarOdd} we choose a slope for a truncated
linear function on each side. The quadratic estimate in
Lemma~\ref{lem:clip} lets us combine the two choices by
Cauchy--Schwarz. Finally, Section~\ref{sec:exceptions} counts the
exceptional orders and illustrates the two arithmetic tests.

\paragraph{Notation.}
Write $e_G(U,W)$ or $e(U,W)$ for the number of edges between disjoint
sets $U,W$ and put $x_+=\max\{x,0\}$. A path or cycle has length
equal to its number of edges. All logarithms are natural. In estimates
as $n\to\infty$, the length $r$ is fixed. The notation $\Omega(g)$
denotes a lower bound by a positive constant times $g$ for all
sufficiently large indices. Constants may depend on $r$.

\section{Even cycles}\label{sec:even}

Fix $k\ge2$. The main step is to show that the bound
$D_{2k}(G)\le kn+1$ forces almost all degrees to lie near two
values $n/2+a$ and $n/2-a$. We then use paths among the vertices
of higher degree to show that only $a=1/2$ and $k=2$ are possible.

\subsection{Constructions}

Adding one edge inside a part of
$K_{\lfloor n/2\rfloor,\lceil n/2\rceil}$ gives the upper bound $kn+2$.
Indeed, every cycle crosses the cut an even number of times, so a
$2k$-cycle avoids the new edge. Its $k$ vertices in each part have
total degree $kn$ in the bipartite graph and gain at most two in all.

For odd $n$, suppose $\Delta(G)=(n+1)/2$ and the maximum-degree
vertices induce a $C_4$-free graph. Then every four-cycle has degree
sum at most $3(n+1)/2+(n-1)/2=2n+1$. We first realise this structure.

\begin{lemma}\label{lem:odd-upper}
If $n=2m+1$ and $m\ge11$, then $f(n,4)\le 2n+1$.
\end{lemma}
\begin{proof}
We need a $C_4$-free graph $F$ on $s=m+2$ vertices with $2s-3$
edges and all degrees between two and four. On $\mathbb Z/s\mathbb Z$
join distinct $x,y$ when $x+y$ belongs to $J=\{0,1,4,6\}$.
The twelve ordered differences of distinct members of $J$ are
$\pm1,\ldots,\pm6$, distinct modulo $s$ since $s\ge13$.
For $x\ne y$, a common neighbour $z$ gives the representation
$x-y=(x+z)-(y+z)$. Both terms of the difference are
uniquely determined, so there is at most one such $z$.

Every vertex has degree four except the solutions of $2x\in J$,
which have degree three. For even $s$ there are six solutions,
two for each of $0,4,6$. For odd $s$ there are four, one for
each member of $J$. The two edge counts are therefore $2s-3$
and $2s-2$, respectively. In the latter case delete any one edge.
This gives the required $F$.

Join an independent set $L$ of size $m-1$ completely to $F$.
We will delete $d_F(x)-2$ cross edges at each $x\in V(F)$ and two
at each vertex of $L$. Make a list in which each $x$ occurs in one
block of $d_F(x)-2$ copies. Its length is $2e(F)-2s=2|L|$ and
each block has size at most two. For $1\le i\le |L|$, delete the
edges from the $i$th vertex of $L$ to the entries in positions
$i$ and $i+|L|$. These entries are distinct since $|L|>2$.

The resulting degrees on $V(F)$ and $L$ are $m+1$ and $m$,
respectively. Hence the graph has $m(m+1)+1=m_n$ edges, and
its maximum-degree vertices induce $F$.
\end{proof}

\subsection{Concentration around two opposite weights}

We will use the following elementary counting fact, also in
Section~\ref{sec:transfer}. We count ordered pairs to allow the
two sets to overlap.

\begin{lemma}\label{lem:even-dense}
Fix $s\ge1$. In a graph on at most $n$ vertices, let $U,W$ be
sets with $\Omega(n^2)$ ordered pairs $(u,w)\in U\times W$ such
that $uw$ is an edge. For sufficiently large $n$ there are
disjoint $s$-sets in $U$ and $W$ with all edges between them.
\end{lemma}
\begin{proof}
If the number of pairs is at least $cn^2$, at least $cn/2$
vertices of $W$ have at least $cn/2$ neighbours in $U$. Together
their neighbourhoods contain $\Omega(n^{s+1})$ occurrences of
$s$-sets. Some $s$-set occurs $\Omega(n)$ times. Its common
neighbours are disjoint from it since there are no loops.
\end{proof}

It suffices to prove that, for large $n$, an $n$-vertex graph
$G$ with $m_n$ edges and $D_{2k}(G)\le kn+1$ must satisfy
\[
 k=2,\qquad n\text{ odd},\qquad D_4(G)=2n+1,\qquad
 \Delta(G)=(n+1)/2,
\]
with the maximum-degree vertices inducing a $C_4$-free graph.
Suppose this fails along a sequence with $n\to\infty$. We may
pass to subsequences throughout, taking $n$ of fixed parity.
Write
\[
 m=n/2,\qquad w(v)=d_G(v)-m,\qquad
 \tau=\sum_v w(v)=2m_n-n^2/2=
 \begin{cases}2&\text{if $n$ is even},\\3/2&\text{if $n$ is odd}.
 \end{cases}
\]
The weight of a cycle is the sum of its vertex weights.
Every $2k$-cycle has weight at most one.

\paragraph{The total positive weight.}
We claim that, with $M=\max_v w(v)>0$,
\begin{equation}\label{eq:even-total}
                     \sum_v w(v)_+=\Omega(nM).
\end{equation}
Otherwise pass to a subsequence on which the left side is $o(nM)$
and $M$ is constant or tends to infinity. Then
$\sum_v|w(v)|=2\sum_v w(v)_+-\tau=o(nM)$.
For constant $M$, delete all vertices of negative weight.
For $M\to\infty$, delete those of weight less than $-M/(4k)$.
Either deletion removes $o(n)$ vertices, using $|w(v)|\ge1/2$
for every nonzero weight in the first case. The remaining graph
has minimum degree at least $m-M/(4k)-o(n)>n/3$.

Take a vertex $x$ of weight $M$. Apply Lemma~\ref{lem:even-dense}
with $s=k$ to its remaining neighbourhood and the remaining
vertices other than $x$. The resulting $K_{k,k}$ contains a path
of length $2k-2$ with both ends in that neighbourhood. Closing
the path through $x$ gives a cycle of weight at least
$M-(2k-1)M/(4k)$ if $M\to\infty$, a contradiction. For constant
$M$ its weight is at least $M$, so $M\le1$. Odd $n$ is impossible
since then $\sum_v|w(v)|\ge n/2$. Thus $n$ is even and $M=1$.

In this last case, no two positive vertices $x,y$ can have
$\Omega(n)$ common nonnegative neighbours. Indeed, apply
Lemma~\ref{lem:even-dense} to these common neighbours and the
nonnegative vertices other than $x,y$. In the resulting $K_{k,k}$,
use one common neighbour for a two-edge path from $x$ to $y$.
Use the other $k-1$ common neighbours, alternating with $k-2$
vertices of the opposite part, for a second path of length $2k-2$.
Their union is a cycle of weight at least two. If there were
three positive vertices, their neighbourhoods on the nonnegative
vertices would have total size at least $3m-o(n)$. Some pair
would then have $\Omega(n)$ common nonnegative neighbours.

Since $\tau=2$, there are exactly two positive vertices $x,y$,
and every other weight is zero. Their neighbourhoods have size
$m+1$ each, so there are two distinct common neighbours $z,z'$.
The cycle $xzyz'x$ already gives a contradiction for $k=2$.
For $k\ge3$, we have $|N(x)\cap N(y)|=o(n)$ by the preceding
argument, so $N(x)\cup N(y)$ misses only $o(n)$ vertices.
As the minimum degree is at least $m$, there are $\Omega(n^2)$
ordered adjacent pairs from $N(z)$ to one of $N(x),N(y)$,
say $N(x)$. Exclude $x,y,z,z'$ and apply Lemma~\ref{lem:even-dense}.
Replace $xz$ on the four-cycle by a path of length $2k-3$,
alternating internally between $k-2$ vertices of $N(x)$ and
$k-2$ vertices of $N(z)$ in the complete bipartite subgraph.
This gives a $2k$-cycle of weight two and proves~\eqref{eq:even-total}.

\paragraph{The two typical weights.}
Let $F$ be the spanning subgraph of edges $xy$ with $w(x)+w(y)>0$.
These edge sums are integers. Taking alternate edges on a
$2k$-cycle in $F$ would give weight at least $k$, so
Lemma~\ref{lem:even-dense} implies $e(F)=o(n^2)$.
Since $\sum_v d_F(v)=2e(F)$, at most $\sqrt{2e(F)}=o(n)$
vertices have $d_F(v)>\sqrt{2e(F)}$. Let $a$ be the largest weight among
the vertices with $d_F(v)\le\sqrt{2e(F)}$. The excluded vertices contribute $o(nM)$ to the
positive sum, so~\eqref{eq:even-total} gives $a=\Omega(M)$.
Only $o(n)$ vertices have weight above $a$. Moreover a vertex
attaining $a$ among those retained has at least $m+a-o(n)$
neighbours of weight at most $-a$, since only its edges in $F$
can lead to larger weights.

Order the vertices by decreasing weight. Assign target weight $a$
to the first $\lfloor m\rfloor$ and $-a$ to the rest.
The two preceding counts show that only $o(n)$ vertices exceed
their targets. Each excess is at most $2M$, so the sum of all
excesses is $o(na)$. The targets sum to at most zero, whereas
the weights sum to $\tau>0$. Hence the total shortfall is at most
the total excess. The sum of the absolute deviations is therefore
$o(na)$.

Pass to a subsequence on which $a$ is constant or tends to infinity.
After removing $o(n)$ exceptions from each group, the remaining
weights are respectively $a+o(a)$ and $-a+o(a)$, uniformly.
Indeed, if the total absolute deviation is $\eta^2na$ with
$\eta=o(1)$, at most $\eta n$ deviations exceed $\eta a$.
For constant $a$ the remaining weights are exactly $a$ and $-a$
by discreteness. Call the remaining vertices \emph{typical high}
and \emph{typical low}, respectively. Call a typical high vertex
\emph{good} if $d_F(v)\le\sqrt{2e(F)}$. All but $o(n)$ typical
high vertices are good.

\paragraph{Completing paths to cycles.}
Set $u=a$ if $a$ is constant and $u=4a/5$ if $a\to\infty$. Put
\[
 H=\{v:w(v)\ge u\},\qquad h=|H|,\qquad
 A=\{v\in H:d_{G[H]}(v)<n/10\},\qquad B=H\setminus A .
\]
Then $h=m+o(n)$, and all but $o(n)$ members of $H$ are good.
Every good vertex belongs to $A$, because every edge within $H$
belongs to $F$. In particular $|B|=o(n)$. Each vertex of $A$
has at least $2n/5-o(n)$ typical low neighbours, since only
$o(n)$ vertices outside $H$ are atypical. Thus any two vertices
of $A$ have at least $3n/10-o(n)$ common typical low neighbours.

We may therefore join any two distinct vertices of $A$ by a
path of length $2j$ for $1\le j\le k$, avoiding any bounded
number of prescribed vertices other than the ends. List $j-1$
new good vertices between the ends and insert a distinct common
typical low neighbour between each consecutive pair. In particular,
if $x\in H$ has two good neighbours, join them with $j=k-1$,
avoiding $x$. Closing through $x$ gives a cycle of weight
\begin{equation}\label{eq:even-close}
                  w(x)+ka-(k-1)a+o(a)=w(x)+a+o(a).
\end{equation}
Here and below the error in such weight computations vanishes
identically when $a$ is constant.

\subsection{The case \texorpdfstring{$a=1/2$}{a = 1/2}}

Here $n$ is odd, $H$ consists of the positive vertices and the
typical low weight is $-1/2$. Put $t=h-m$. Given any $k$-set
$Q\subseteq A$, place its vertices in cyclic order and insert a
distinct common typical low neighbour in each gap. For $k=2$ use
two distinct common neighbours of the same pair. We get
\[
                      \sum_{x\in Q}(w(x)-1/2)\le1 .
\]
The summands are nonnegative integers, so all members of $A$
have weight $1/2$ apart from at most one of weight $3/2$.
Each $x\in B$ has at least $n/10$ neighbours in $H$, hence two
good neighbours. By~\eqref{eq:even-close}, $w(x)+1/2\le1$.
All weights outside $H$ are at most $-1/2$, giving
$3/2=\tau\le h/2+1-(n-h)/2=t+1$. Thus $t\ge1/2$.

Suppose $x\in A$ has weight $3/2$. It has at least
$m+3/2-(n-h)=t+3/2\ge2$ neighbours in $H$. We can find a
three-vertex path in $G[H]$ containing $x$ with both ends in $A$.
Use two neighbours in $A$ if possible. Otherwise use a neighbour
in $B$ as the centre and another of its many neighbours in $A$
as the other end. Join the ends by the path constructed above
with $j=k-1$, avoiding the centre. The resulting cycle contains
$k+1$ high vertices, including $x$, and $k-1$ typical low vertices.
Its weight is at least two, a contradiction.

Consequently $\Delta(G)=m+1/2$ and $H$ is precisely the set of
maximum-degree vertices. The preceding weight bound now gives
$3/2=\tau\le t$. Write $e(H)=e(G[H])$.
Subtracting the two degree sums cancels the cross edges, so
\[
 2e(H)\ge\sum_{x\in H}d_G(x)-\sum_{y\notin H}d_G(y)
 \ge h(m+1/2)-(n-h)(m-1/2)=n(t+1/2)\ge2n.
\]
If $k=2$, then $G[H]$ is $C_4$-free since a four-cycle in it
would have weight two. It contains a three-vertex path with both
ends in $A$. When $B\ne\varnothing$ take the centre in $B$,
and when $B=\varnothing$ use $e(H)\ge n>h/2$.
Closing this path through a common typical low neighbour gives
a four-cycle of weight one. This proves all the required conclusions
for $k=2$.

Suppose $k\ge3$. There is no five-vertex path in $G[H]$ with both
ends in $A$. Joining its ends with $j=k-2$ and avoiding its interior
would give a $2k$-cycle with $k+2$ high vertices and $k-2$ typical
low vertices, of weight two.

Each $b\in B$ has at least $n/11$ neighbours in $A$ for large
$n$, and these neighbourhoods are disjoint. Indeed, a common
neighbour $v\in A$ of distinct $b,b'\in B$ gives a forbidden path
$x b v b' x'$ upon choosing distinct $x,x'\in A\setminus\{v\}$
adjacent to $b,b'$, respectively. Thus $|B|=O(1)$, and for
$S=\bigcup_{b\in B}(N(b)\cap A)$ we have $e(A,B)=|S|$.

No three-vertex path in $G[A]$ starts in $S$, since it could
be extended at that end through $B$ to a new vertex of $A$.
Hence $G[S]$ has maximum degree at most one, and each vertex of
$T=N_{G[A]}(S)\setminus S$ has exactly one neighbour in $A$.
All edges of $G[A]$ incident with $S\cup T$ therefore number at
most $|S|/2+|T|$. The subgraph on $A\setminus(S\cup T)$ has no
five-vertex path, so the Erd\H{o}s--Gallai path theorem~\cite{EG}
gives
\[
 e(H)\le O(1)+|S|+|S|/2+|T|+3|A\setminus(S\cup T)|/2
       \le 3|A|/2+O(1)<n .
\]
This contradicts $e(H)\ge n$.

\subsection{A matching on the high side}

It remains to exclude $a\ge1$. By~\eqref{eq:even-close} no
$x\in H$ has two good neighbours, since $w(x)+a+o(a)>1$.
As all but $o(n)$ vertices of $H$ are good, every member of
$H$ has $o(n)$ neighbours in $H$, uniformly. Thus $A=H$, and
each member of $H$ misses only $o(n)$ vertices outside $H$ by
its degree bound $m+u$ and $h=m+o(n)$.
If $G[H]$ contained a three-vertex path, we could close it
with $j=k-1$ as above. The resulting cycle would have weight
at least $3u+(k-2)a-(k-1)a+o(a)=3u-a+o(a)>1$. Hence
\begin{equation}\label{eq:even-matching}
                        \Delta(G[H])\le1 .
\end{equation}

Choose a constant $0<\delta<1/1000$, also satisfying
$\delta a<1/1000$ if $a$ is constant. Partition the complement
of $H$ into
\[
 Y=\{v\notin H:|N(v)\cap H|\ge\delta n\},\qquad
 X=V(G)\setminus(H\cup Y),\qquad s=|X|.
\]
Since each vertex in $X$ misses at least $h-\delta n$ vertices
in $H$ and there are $o(n^2)$ missing pairs across the cut,
$s=o(n)$ and $|Y|=m+o(n)$. By~\eqref{eq:even-matching},
\[
 h(m+u)\le\sum_{x\in H} d_G(x)\le h(1+|Y|)+\delta ns .
\]
Substitute $|Y|=n-h-s$ and use $h>n/3$ to get
\begin{equation}\label{eq:even-size}
                    h+s-m\le1-u+3\delta s .
\end{equation}

\paragraph{A common reference weight.}
We will compare the weights in $H$ and $Y$ with a pair of
opposite weights $b,-b$ chosen so that each $k$-set in $H$
can be completed to a cycle using vertices in $Y$ of weight at
least $-b$. Let $t$ be the larger of the number of atypical
vertices in $Y$ and the maximum number of vertices of $Y$ missed
by one vertex of $H$. Then $t=o(n)$. Set $L=kt+2k$ and let $Y^*$
consist of the $L$ heaviest vertices of $Y$, breaking ties arbitrarily.
Every $k$-set in $H$ has at least $L-kt=2k$ common neighbours
in $Y^*$.

Let $-b$ be the least weight in $Y^*$. As $L>t$ and $|Y|-t\ge L$,
there is a typical low vertex in $Y^*$ and there are at least
$L$ typical low vertices in $Y$. These two facts bound the
$L$th largest weight from above and below, respectively. Hence
$b=a+o(a)$, with $b=a$ when $a$ is constant. In particular $b\ge1$.
Since $w(x)<u$ on $X$, we have
\begin{equation}\label{eq:even-gap}
 b-w(x)\ge g\quad(x\in X),\qquad
 g=\begin{cases}1&\text{if $a$ is constant},\\
 b/10&\text{if $a\to\infty$},
 \end{cases}
 \qquad 6b\delta\le g/2 .
\end{equation}
Here $b-w(x)$ is integral, and in the second case $u/b\to4/5$.

\paragraph{Averaging over neighbours.}
Put
\[
 z_x=w(x)-b\quad(x\in H),\qquad z_y=w(y)+b\quad(y\in Y),
 \qquad R=\sum_{x\in H}(-z_x)_+ .
\]
All $z$-values are integers, and those on $Y^*$ are nonnegative.
For every $k$-set $Q\subseteq H$,
\begin{equation}\label{eq:even-subsets}
 \sum_{x\in Q}z_x\le1,\qquad
 z_y+\sum_{x\in Q}z_x\le1\quad
       \text{if }y\in Y\text{ and }Q\subseteq N(y).
\end{equation}
For the first inequality alternate $Q$ with $k$ common neighbours
in $Y^*$. For the second use $y$ and $k-1$ such common neighbours
distinct from $y$. In either cycle the contributions of $b$ and
$-b$ cancel.

Average the first inequality over $Q$ containing a given $x$,
and the second over $Q\subseteq N(y)\cap H$ for a given $y$.
The sum of the $z$-values over any subset of $H$ is at least
$-R$, so
\[
 z_x\le1+\frac{(k-1)R}{h-1},\qquad
 z_y\le1+\frac{kR}{|N(y)\cap H|}\le1+\frac{kR}{\delta n}.
\]
At most $k-1$ of the $z_x$ are positive by~\eqref{eq:even-subsets},
and fewer than $L$ of the $z_y$ are positive by the choice of $b$.
Since $L=o(n)$, the sum of the positive parts on both sets is
$o(n)+o(1)R$. Summing the weights, using $w(x)\le b-g$ on $X$,
then applying~\eqref{eq:even-size} and~\eqref{eq:even-gap}, gives
\begin{align*}
 \tau&\le bh-b|Y|+(b-g)s+o(n)-(1-o(1))R\\
     &=2b(h+s-m)-gs+o(n)-(1-o(1))R\\
     &\le 2b(1-u)-gs/2+o(n)-(1-o(1))R .
\end{align*}
Since $\tau>0$ and $u\ge1$, it follows that $R=o(n)$.
The upper bound for $z_y$ and integrality now give $z_y\le1$
for every $y\in Y$. Also
$H_0=\{x\in H:z_x\ge0\}$ omits at most $R=o(n)$ vertices of $H$.
We can therefore extend the set of all $x\in H$ with $z_x>0$
to a $k$-set in $H_0$. By~\eqref{eq:even-subsets},
$\sum_{x\in H}(z_x)_+\le1$.

\paragraph{Counting missing edges.}
Put $Y_+=\{y\in Y:z_y=1\}$ and $p=|Y_+|$.
Any two vertices $y_1,y_2$ of $Y_+$ have at most one common
neighbour in $H_0$. For $k=2$, two such neighbours would give
a four-cycle of weight at least two. For $k\ge3$, even one
common neighbour $x$ would give a path $x_1y_1xy_2x_2$, where
$x_1,x,x_2$ are distinct members of $H_0$, since each $y_i$
has at least $\delta n-o(n)$ neighbours there. Choose $k-3$
more vertices of $H_0$. Close the path through them using $k-2$
common neighbours of the $k$ chosen high vertices in $Y^*$,
avoiding $y_1,y_2$. Again the weight is at least two.

Each pair in $H_0$ thus belongs to at most one of the
neighbourhoods of vertices of $Y_+$. Counting these pairs gives
\[
             p\binom{\lfloor\delta n/2\rfloor}{2}\le\binom h2 ,
\]
so $p=O(1)$. Conversely, at most $\binom p2$ vertices of $H_0$
see two or more vertices in $Y_+$. This leaves at least $n/3$
vertices of $H_0$ seeing at most one. Since $e(H,X)\le\delta ns$,
some such vertex $x$ has at most $3\delta s$ neighbours in $X$.
By~\eqref{eq:even-matching},
\[
 m+b\le d_G(x)\le1+|Y|-(p-1)_++3\delta s .
\]
In particular $h+s-m\le1-b-(p-1)_++3\delta s$. Summing the
weights again, now using the bounds $1$ and $p$ for the total
positive deviations on $H$ and $Y$, respectively, we obtain
\begin{align}
 \tau&\le 2b(h+s-m)-gs+1+p \nonumber\\
 &\le 2b(1-b)-2b(p-1)_++1+p-gs/2 \nonumber\\
 &\le 2b(1-b)+2-|p-1|-gs/2 .\label{eq:even-excess}
\end{align}
The last two steps use $6b\delta\le g/2$ and $b\ge1$,
respectively.

For $b\ge3/2$ the last expression is at most $1/2$, whereas
$\tau\ge3/2$. Since $b\ge1$ and $m+b$ is an integer, only
$b=1$ and even $n$ remain. Now $\tau=2$, so equality throughout
\eqref{eq:even-excess} forces $s=0$, $p=1$ and $h=m$.
Equality in the first line requires $z_x=1$ for some $x\in H$.
This vertex has degree $m+2$ and at most $n-h=m$ neighbours
outside $H$, contradicting~\eqref{eq:even-matching}.

For $a=1/2$ we proved all the required assertions, and for $a\ge1$
we have obtained a contradiction in every case. Together with the
constructions this proves Theorem~\ref{thm:even}.\hfill\qedsymbol

\section{Odd cycles and the rounding of the part size}\label{sec:oddsetup}
Throughout the proof for odd cycles we fix $r=2k+1\ge5$ and use
the notation in~\eqref{eq:const}. Consider a partition into an
independent set of size $n-b$ and a set of size $b$, with all
cross edges present. Each vertex of the independent set has degree
$b$. To reach $m_n$ edges we must add $m_n-b(n-b)$ edges on the
other side. The mean degree there, measured in the whole graph,
will be
\[
 n-b+\frac{2(m_n-b(n-b))}{b}=\frac{2m_n}{b}-(n-b).
\]
If $b/n$ tends to $x\in(0,1)$, the two normalised degrees suggested by
this construction are $x$ and $x-1+1/(2x)$. For $x>1/2$ the first
is larger. Since a cycle can use at most $k$ vertices of the
independent set, distributing the internal edges evenly suggests
minimising
\[
 kx+(k+1)\left(x-1+\frac1{2x}\right)
 =rx-(k+1)+\frac{k+1}{2x}.
\]
Its minimum is $y$, attained at $x=\sqrt{(k+1)/(2r)}$. This explains
the three constants
\[
 \alpha=\sqrt{\frac{r+1}{4r}},\qquad
 \beta=\alpha-1+\frac{1}{2\alpha},\qquad
 \gamma=\alpha+\beta-1=\frac{(2\alpha-1)^2}{2\alpha}>0 .
\]
At $x=\alpha$, the limiting normalised mean degree on the larger
side is $\beta$, of which $\gamma$ comes from internal edges. We will use
\[
 1-\alpha<\beta<1/2<\alpha,\qquad
 (1-\alpha)\alpha+\alpha\beta=1/2,\qquad
 k\alpha+(k+1)\beta=y<r/2 .
\]
For integers $1\le b<n$ set
\begin{align*}
 F_n(b)&=kb+(k+1)\left(\frac{2m_n}{b}-(n-b)\right),\\
 U_n(b)&=kb+(k+1)\left\lceil\frac{2m_n}{b}-(n-b)\right\rceil,
 \qquad U_n=\min_{1\le b<n} U_n(b).
\end{align*}

The ceiling replaces the mean degree on the larger side by its
smallest possible integer upper bound. Thus $U_n$ is precisely
the minimum in~\eqref{eq:formula}. We allow all integer sizes
during the minimisation and verify feasibility at every minimiser below.

\subsection{The integer minimum}
Since $kb\equiv-b\pmod{k+1}$, $U_n(b)$ is the least integer
at least $F_n(b)$ congruent to $-b$ modulo $k+1$. Completing the
square in $b$ gives
\begin{equation}\label{eq:round}
 F_n(b)-yn
 =\frac{r(b-\alpha n)^2+2(k+1)(m_n-n^2/4)}{b}>0.
\end{equation}
Since $r^2<D_0<(r+1)^2$, the number $yn$ is irrational.
Thus $U_n\ge t_n$. To decide whether equality holds, shift
the target by $(k+1)n$. An integer $q$ can equal
$U_n(b)+(k+1)n$ only if $b\equiv-q\pmod{k+1}$. In this residue
class there is no rounding to account for when comparing with $q$.
Indeed, $U_n(b)+(k+1)n$ is the least integer in the class of $q$
at least $rb+2(k+1)m_n/b$. Consequently
\begin{align*}
 U_n(b)+(k+1)n\le q
 &\quad\Longleftrightarrow\quad rb^2-qb+2(k+1)m_n\le0\\
 &\quad\Longleftrightarrow\quad (2rb-q)^2\le q^2-4D_0m_n.
\end{align*}
As $b=-q+(k+1)j$ runs over this class, $2rb-q$ runs over
$-(2r+1)q+D_0\mathbb Z$. Its least absolute value is therefore
$d(q)$ as defined in the introduction.
For $q=X_n$ or $X_n+1$, the minimising integer $b$ satisfies
$|b-q/(2r)|\le D_0/(4r)$. Since $\sqrt{D_0}/(2r)=\alpha$,
we have $b=\alpha n+O_r(1)$, which lies in $[1,n-1]$ for large $n$.

Since $d(q)\le D_0/2$ and $r$ is fixed, for large $n$ we have
\[
 (X_n-1)^2<D_0n^2<4D_0m_n+d(q)^2
 \le D_0n^2+4D_0+D_0^2/4<(X_n+1)^2 .
\]
For the last inequality it suffices that
$2n\sqrt{D_0}>4D_0+D_0^2/4$. Thus for $q=X_n+1$ some $b$ in
the prescribed residue class satisfies $U_n(b)+(k+1)n\le X_n+1$,
and $U_n\le t_n+1$. Since any minimiser giving
$U_n=t_n$ must have $b\equiv-X_n\pmod{k+1}$, the smaller value
occurs exactly when $4D_0m_n+d_n^2\le X_n^2$, including equality.
The same display now gives the single formula
\[
 U_n=\left\lceil\sqrt{4D_0m_n+d_n^2}\right\rceil-(k+1)n .
\]
This proves the equivalence of~\eqref{eq:onevalue} and
\eqref{eq:formula} and the criterion in Corollary~\ref{cor:sharp}
for $U_n$.

Two consequences will be useful. First, if the smaller value fails,
then $0<X_n^2-D_0n^2<4D_0+D_0^2/4$. Dividing by $X_n+n\sqrt{D_0}$
gives
\begin{equation}\label{eq:tiny}
 U_n=t_n+1\quad\Longrightarrow\quad t_n-yn=O_r(1/n).
\end{equation}
Second, the minimisers giving $U_n=t_n$ are precisely the integers
$1\le b<n$ satisfying
\begin{equation}\label{eq:test}
 b\equiv-t_n\pmod{k+1},\qquad rb^2-X_n b+2(k+1)m_n\le0.
\end{equation}
We call such integers \emph{admissible}.

\subsection{The construction}\label{sec:construction}
The construction is an adaptation of the example for degree sums
on triangles attributed to Erd\H{o}s and Laskar in~\cite[Section~2]{Fan}.
By~\eqref{eq:round}, every minimiser $b$ has $b=\alpha n+O(\sqrt n)$.
Start with $K_{n-b,b}$ and add $q=m_n-b(n-b)$ edges in the part of
size $b$. Since
$q/n^2\to(\alpha-1/2)^2\in(0,\alpha^2/2)$, we have
$0<q<\binom b2$ for large $n$.
Choose the internal degrees to differ by at most one. This is possible
by minimising the sum of their squares. If $d(u)\ge d(v)+2$ in the
internal graph, move an edge from $u$ to $v$ using a vertex in
$N(u)\setminus(N(v)\cup\{v\})$ to decrease this sum.
The independent part has degree $b$. The other degrees are at most
\[
 n-b+\left\lceil 2q/b\right\rceil
 =\left\lceil 2m_n/b-(n-b)\right\rceil=(\beta+o(1))n<b.
\]
An $r$-cycle uses at most $k$ vertices of the independent part,
since each such vertex must be followed by one in the other part.
Its degree sum is therefore at most
$kb+(k+1)\lceil 2m_n/b-(n-b)\rceil=U_n$. This proves the upper bound.

\subsection{Extremal partitions}\label{sec:partition-test}

The construction above uses every cross edge. We now allow some of
these edges to be missing and ask when the resulting family contains
every graph with $D_r(G)\le t_n$.

For any integer $p\equiv-t_n\pmod{k+1}$ put
\begin{equation}\label{eq:budget}
 c_p=\frac{t_n-kp}{k+1},\qquad L_p=p(n-p+c_p)-2m_n .
\end{equation}
When $1\le p<n$, we have
\[
 L_p=\frac{p}{k+1}\big(t_n-F_n(p)\big).
\]
Thus $p$ is admissible if and only if $L_p\ge0$ in this range and
residue class. For an admissible $b$, write $a=n-b$, $c=c_b$ and
$L=L_b$. By~\eqref{eq:round},
\begin{equation}\label{eq:admissible-est}
 b=\alpha n+O_r(\sqrt n),\qquad c=\beta n+O_r(\sqrt n),\qquad
 0\le L<\frac b{k+1}.
\end{equation}
In particular $c<b$ and $L<a$ for large $n$, since $\alpha<2/3$.

The distance function $d(q)$ used to evaluate $U_n$ gives a second
arithmetic test. Put
\begin{equation}\label{eq:partition-test}
 Q_n=X_n+r,\qquad E_n=Q_n^2-2D_0(n+2m_n)-d(Q_n)^2 .
\end{equation}

\begin{theorem}[Extremal partitions]\label{thm:rigid}
Fix an odd integer $r=2k+1\ge5$. For all sufficiently large $n$,
consider the following conditions on a graph $G$ of order $n$ and
size $m_n$.
\begin{enumerate}
\item[(i)] $D_r(G)\le t_n$.
\item[(ii)] There is a partition $A,B$ of $V(G)$ such that
$A$ is independent, $b=|B|$ is admissible and $d_G(v)\le c_b$ for
every $v\in B$.
\end{enumerate}
Condition \textup{(ii)} implies \textup{(i)}. The converse holds for
every such $G$ if and only if $E_n<0$. If $E_n\ge0$, then
$f(n,r)=t_n$ and some extremal graph has no partition as in
\textup{(ii)}.
\end{theorem}

At orders with $f(n,r)=t_n$, the theorem tells us exactly when
\textup{(ii)} characterises all extremal graphs. At orders with
$f(n,r)=t_n+1$, neither condition can hold. The following result
describes the graphs satisfying \textup{(ii)} for every admissible
part size, irrespective of the sign of $E_n$.

\begin{proposition}\label{prop:realise}
Under the hypotheses of Theorem~\ref{thm:rigid}, a partition satisfying
\textup{(ii)} is unique. In fact $b=\Delta(G)$ and $B=N_G(x)$ for
every vertex $x$ of maximum degree. If $M$ cross edges are missing,
then
\begin{equation}\label{eq:rigid-budget}
 M+\sum_{v\in B}(c-d_G(v))=L .
\end{equation}
Conversely, fix an admissible $b$ and prescribe any $M\le L$ missing
cross edges. Let $u_v$ count those incident with $v\in B$. There is
a graph satisfying \textup{(ii)} with precisely these omissions and
with $c-d_G(v)=w_v$ on $B$ for any integers $w_v$ satisfying
\[
 0\le w_v\le c-a+u_v,\qquad \sum_{v\in B} w_v=L-M .
\]
\end{proposition}

\begin{proof}
Since $A$ is independent, its degree sum is $ab-M$. Subtracting
this from $2m_n$ proves~\eqref{eq:rigid-budget}. As $M\le L<a$,
some vertex in $A$ is adjacent to all of $B$. Every vertex in $B$
has degree at most $c<b$. Thus $\Delta(G)=b$ and the neighbourhood
of any maximum-degree vertex is precisely $B$.

For the converse, put $s=c-a$ and $q=m_n-ab$. We have
\[
 s=(\gamma+o(1))n,\qquad bs=2q+L .
\]
The internal degree required at $v\in B$ is $p_v=s+u_v-w_v$.
The bounds on the $w_v$ are necessary and admit a choice, since
$s\ge1$ and we may give one unit of deficit to each of $L-M$
distinct vertices. For any allowed choice the $p_v$ are nonnegative
integers with sum $bs+M-(L-M)=2(q+M)$.

By the Erd\H{o}s--Gallai criterion~\cite{EGdegrees}, it suffices to
prove for every $I\subseteq B$ of size $j\ge1$ that
\[
 j(j-1)+\sum_{v\in B\setminus I}\min(j,p_v)-\sum_{v\in I}p_v\ge0 .
\]
Replacing each $p_v$ by $s$ changes the left side by at most
$\sum_{v\in B}|p_v-s|\le\sum_{v\in B}(u_v+w_v)=L$.
For $j\le s$ the left side is therefore at least
\[
 j(b-1-s)-L\ge b-1-s-L
 \ge \big(1-\beta-\alpha/(k+1)-o(1)\big)n>0,
\]
using $\beta<1/2$ and $\alpha<2/3$. For $j>s$ the corresponding
lower bound is $(j-s)^2+s(b-s)-j-L>0$, since $s(b-s)=\Omega(n^2)$.
Realising this sequence on $B$ and adding the prescribed $ab-M$
cross edges gives the required graph.
\end{proof}

\subsection{The arithmetic obstruction}\label{sec:obstruction}

We first prove the easy implication of Theorem~\ref{thm:rigid}.
In a partition as in \textup{(ii)}, an $r$-cycle uses at most $k$
vertices of $A$. Since $c<b$, its degree sum is at most
$kb+(k+1)c=t_n$.

To see how the converse can fail, consider a part of size $p+1$
in which the degrees are at most $c_p$. If the remaining $n-p-1$
vertices form an independent set and each has degree $p$, where
$p>c_p$, the same cycle bound holds. The difference between the
degree sum allowed by these bounds and the required sum is
\[
 J_p=(n-p-1)p+(p+1)c_p-2m_n=L_p-(p-c_p).
\]
Completing the square gives
\begin{equation}\label{eq:J}
 2D_0J_p=Q_n^2-2D_0(n+2m_n)-\big(2r(p+1)-Q_n\big)^2 .
\end{equation}
As $p$ ranges over the integers congruent to $-t_n$ modulo $k+1$,
we have $p+1\equiv-Q_n\pmod{k+1}$. Hence $2r(p+1)-Q_n$ runs through
$-(2r+1)Q_n+D_0\mathbb Z$. It follows that
\begin{equation}\label{eq:Jmax}
 E_n=2D_0\max_{p\equiv-t_n\pmod{k+1}}J_p .
\end{equation}

Write $\tau_n=t_n-yn$ for the rounding error and put
\begin{equation}\label{eq:kappa}
 \kappa=\sqrt{D_0}-r
 =\frac{(k+1)(\alpha-\beta)}{\alpha}
 =\frac{(k+1)(1-\alpha)}{\alpha}-k\in(0,1/2).
\end{equation}
With $\epsilon_n=n\bmod 2$ we have
\[
 Q_n-(n+1)\sqrt{D_0}=\tau_n-\kappa,\qquad
 2D_0(n+2m_n)=D_0(n+1)^2+D_0(3-\epsilon_n).
\]
Since $d(Q_n)\le D_0/2$, these identities give
\begin{equation}\label{eq:threshold}
 \tau_n<\kappa\quad\Longrightarrow\quad E_n<0
 \quad\Longrightarrow\quad \tau_n\le\kappa+O_r(1/n).
\end{equation}
Equality $\tau_n=\kappa$ is impossible by irrationality.
Section~\ref{sec:exceptions} gives infinitely many orders for each
of $E_n<0$, $E_n=0$ and $E_n>0$ with $\tau_n$ just above $\kappa$.

\paragraph{The construction when $E_n\ge0$.}
Choose $p$ with $J_p\ge0$. By~\eqref{eq:J},
$p+1=\alpha n+O_r(\sqrt n)$ and $c_p=\beta n+O_r(\sqrt n)<p$.
Set $a=n-p-1$ and $b=p+1$. From a complete bipartite graph with
parts $A,B$ of sizes $a,b$, delete a matching saturating $A$.
Every vertex in $A$ now has degree $p$. Add $q=m_n-ap$ edges inside
$B$ with internal degrees differing by at most one, as in
Section~\ref{sec:construction}. This is possible since
$q/n^2\to(\alpha-1/2)^2\in(0,\alpha^2/2)$.

Assign the larger internal degrees first to the vertices of $B$
covered by the matching. Their cross degrees are $a-1$, and the
other cross degrees are $a$, so the total degrees in $B$ differ
by at most one. Their sum is $2m_n-ap=bc_p-J_p\le bc_p$.
Thus every vertex of $B$ has degree at most $c_p$ and
$D_r(G)\le kp+(k+1)c_p=t_n$.

Since $p>c_p$, every vertex of $A$ has maximum degree. Any two
of these vertices have distinct neighbourhoods, as the deleted
edges form a matching. Proposition~\ref{prop:realise} therefore
rules out a partition as in \textup{(ii)}.

It remains to prove that $D_r(G)\ge t_n$ for all graphs of order
$n$ and size $m_n$, and to recover the partition when $E_n<0$.
These two steps will also give the exact minimum. Indeed, if
$D_r(G)<U_n$, the first step forces $D_r(G)=t_n$ and $U_n=t_n+1$.
Then~\eqref{eq:tiny} and~\eqref{eq:threshold} give $E_n<0$, so the
second step yields an admissible part size, contradicting $U_n=t_n+1$.

\section{From weighted walks to simple cycles}\label{sec:transfer}

The stability theorem below bounds the degrees on a graph in which
every closed walk of length $r$ has bounded weight. We prove it in
Sections~\ref{sec:structure}--\ref{sec:scalarOdd}. Here we show how
to apply it when we have a degree-sum bound only on simple cycles.
The key is to separate repeated positions of a walk by resampling.

\subsection{The weighted theorem}

A weighted graph consists of a finite symmetric matrix $W$ with entries
in $[0,1]$ and a vector $x$ of positive vertex masses summing to one.
The mass of a set $I$, the degree vector and the mean degree are
\[
 |I|=\sum_{i\in I}x_i,\qquad d=Wx,\qquad m=x^\top Wx .
\]
In the support graph, $i\sim j$ if and only if $W_{ij}>0$, allowing
$i=j$. Neighbourhoods refer to this graph. Unless otherwise specified,
a walk is a cyclic list of $r$ vertices in which consecutive entries
are adjacent, including the last and the first. Entries may repeat.
The weight of a walk is the sum of the degrees at its positions,
counted with multiplicity. A weighted graph is \emph{feasible} if
every such walk has weight at most $y$.

\begin{theorem}\label{thm:stable}
Every feasible weighted graph has $m\le1/2$. For any sequence of
feasible weighted graphs with $m\to1/2$,
\[
 \sum_i x_i\phi(d_i)\longrightarrow0,\qquad
 \phi(t)=(t-\alpha)^2(t-\beta)^2(t-1/2)^2 .
\]
\end{theorem}

Two graphs on two vertices explain the three zeros of $\phi$.
In both, the edge between the vertices has weight one. Equal masses
and no loops give degrees $1/2,1/2$ and no odd closed walk. With
masses $1-\alpha,\alpha$ and a single loop of weight $\gamma/\alpha$
at the second vertex, the degrees are $\alpha,\beta$. At most $k$
positions of a walk can be occupied by the first vertex, so the
weight is at most $k\alpha+(k+1)\beta=y$. Both graphs have mean
degree $1/2$. Corollary~\ref{cor:weighted-equality} describes all
cases of equality.

\subsection{Concentration in simple graphs}

For simple graphs we again use $|I|$ for cardinality. The strict
inequality $e(G)>n^2/4$ will allow us to discard the zero $1/2$ of $\phi$.

\begin{proposition}\label{prop:concentrate}
Let $G$ range over a sequence of simple graphs with $n\to\infty$,
$e(G)=m_n$ and $D_r(G)\le yn+o(n)$. There are disjoint vertex sets
$A_{\rm typ},B_{\rm typ}$ with
\[
 \begin{array}{c|cc}
   &\text{size}&\text{degree in }G\text{ of every member}\\ \hline
 A_{\rm typ}&(1-\alpha+o(1))n&(\alpha+o(1))n\\
 B_{\rm typ}&(\alpha+o(1))n&(\beta+o(1))n .
 \end{array}
\]
The set $A_{\rm typ}$ is independent, and the degree estimates are
uniform within each set. Moreover, uniformly over all edges $xy$
with $d_G(x),d_G(y)\ge(\beta-\gamma/2)n$,
\begin{equation}\label{eq:local-edge}
                d_G(x)+d_G(y)\le(\alpha+\beta+o(1))n .
\end{equation}
\end{proposition}

\begin{proof}
Write $p_v=d_G(v)/n$. We first prove that
\begin{equation}\label{eq:phiG}
                    \frac1n\sum_v\phi(p_v)=o(1).
\end{equation}

\paragraph{Separating repeated positions.}
Sample $\ell=\lfloor\log n\rfloor$ vertices $X_1,\ldots,X_\ell$
independently and uniformly from $V(G)$. A cyclic list of $r$ sample
indices is \emph{bad} if the corresponding vertices form a walk in
$G$ whose sum of degrees in $G$, counted with multiplicity, exceeds
$D_r(G)$.

Fix a list and let $p$ be the probability that it is bad. If an index
occurs $j\ge2$ times, replace one occurrence by a new index with a
fresh independent draw. We claim that the resulting list is bad with
probability at least $p^2$. We may assume $p>0$, so no two consecutive
indices are equal. Condition on all the original draws except the
one at the repeated index, and let $q$ be the conditional probability
that the original list is bad. With conditional probability $q^2$ the
list is bad both when all $j$ occurrences use the old draw and when
all use the fresh draw. In this event the single replacement also
gives a walk, since neither neighbour of the replaced position uses
that index. Its degree sum is the convex combination of the two sums
with coefficients $1-1/j$ and $1/j$, and so exceeds $D_r(G)$.
Taking expectations gives the claim since $\mathbb E q^2\ge p^2$.

After at most $r-1$ replacements the indices are distinct. Their
independent draws can form a bad walk only if two draws coincide,
since otherwise we have a simple $r$-cycle. Hence
\[
 p^{2^{r-1}}\le\binom r2/n.
\]
As $r$ is fixed, a union bound over the $\ell^r$ lists shows that
with probability $1-o(1)$ no list is bad.

\paragraph{Transferring the degree bound.}
Give each sample index mass $1/\ell$ and put
$W_{ij}=\mathbf1_{\{X_iX_j\in E(G)\}}$. Conditional on $X_i$, the
weighted degree $p'_i$ has distribution
$\ell^{-1}\operatorname{Bin}(\ell-1,p_{X_i})$, with mean within
$1/\ell$ of $p_{X_i}$. Hoeffding's inequality~\cite{Hoeffding} and
a union bound give, for large $\ell$,
\[
 \Pr\left(\max_i|p'_i-p_{X_i}|>\ell^{-1/4}\right)
 \le 2\ell\exp\left(-\frac{2(\ell^{3/4}-1)^2}{\ell-1}\right)=o(1).
\]
The sample means of $p_{X_i}$ and $\phi(p_{X_i})$ have variance
$O(1/\ell)$, so with probability $1-o(1)$ each is within
$\ell^{-1/4}$ of its population mean. Fix a sample satisfying all
these estimates with no bad list.

Every walk in the support has weight at most
$D_r(G)/n+r\ell^{-1/4}\le y+o(1)$. Multiplying $W$ by
$y/\max\{y,D_r(G)/n+r\ell^{-1/4}\}=1-o(1)$ gives a feasible
weighted graph with degrees $p_{X_i}+o(1)$ uniformly in $i$.
Its mean degree is $2m_n/n^2+o(1)\to1/2$. By uniform continuity
the mean of $\phi$ on its degrees is $n^{-1}\sum_v\phi(p_v)+o(1)$.
Theorem~\ref{thm:stable} now gives~\eqref{eq:phiG}.

\paragraph{A positive proportion near $\beta$.}
Let $A_{\rm typ},B_{\rm typ},J$ be the classes in which $p_v$ is
within $\eta_n$ of $\alpha,\beta,1/2$, respectively, where
$\eta_n=(n^{-1}\sum_v\phi(p_v))^{1/12}+1/n$. These classes are
disjoint for large $n$ and omit at most $\eta_n^6n=o(n)$ vertices,
since each omitted vertex has $\phi(p_v)\ge\eta_n^6$.

Suppose along a subsequence that $|B_{\rm typ}|=o(n)$. Put
$\delta=r/2-y>0$ and delete all vertices of degree less than
$(1/2-\delta/(2r))n$. Only $p=o(n)$ vertices are deleted, as both
$A_{\rm typ}$ and $J$ survive. The remaining graph $H$ on $N=n-p$
vertices has minimum degree at least $(1/2-\delta/(2r))n-p>2N/5$
for large $n$, since $\delta=1/(4(r+1/2+\sqrt{D_0}))$. Moreover,
\[
 e(H)-N^2/4\ge m_n-n^2/4+p\left(\frac{\delta n}{2r}-\frac p4\right)>0 .
\]
Take a triangle in $H$ by Mantel's theorem. Its three neighbourhoods
have total size greater than $6N/5$ and union of size at most $N$.
Thus some edge $xy$ of the triangle has a common neighbourhood $Q$
of size greater than $N/15$.

Each vertex of $Q$ has more than $2N/5-2$ neighbours in
$V(H)\setminus\{x,y\}$. Apply Lemma~\ref{lem:even-dense} with $s=k$
to these two sets in $H$. In the resulting $K_{k,k}$, alternate the
$k$ vertices chosen from $Q$ with $k-1$ vertices of the other part.
The resulting path has length $2k-2$ and both ends in $Q$. Joining
these ends to $x$ and $y$, respectively, and adding $xy$ gives a
simple $r$-cycle in $H$. Its degree sum in $G$ is at least
$(r/2-\delta/2)n=(y+\delta/2)n$, a contradiction.
Thus $|B_{\rm typ}|=\Omega(n)$.

\paragraph{An edge bound and the sizes of the classes.}
Since the mean of the $p_v$ is $1/2+o(1)$,
\[
 (\alpha-1/2)|A_{\rm typ}|=(1/2-\beta)|B_{\rm typ}|+o(n).
\]
In particular $|A_{\rm typ}|=\Omega(n)$. Given an edge $xy$ as in
\eqref{eq:local-edge}, list $k-1$ distinct vertices of $A_{\rm typ}$
between $x$ and $y$, avoiding both. In each consecutive pair at least
one vertex is in $A_{\rm typ}$, so the common neighbourhood has size
at least $(\alpha+\beta-\gamma/2-1-o(1))n=(\gamma/2-o(1))n$.
For each pair choose a distinct common neighbour from the union of
the three classes, avoiding the listed vertices. Inserting these
neighbours and closing by $yx$ gives an $r$-cycle of degree sum at least
\[
 d_G(x)+d_G(y)+\big((k-1)\alpha+k\beta-o(1)\big)n .
\]
Comparison with $D_r(G)\le yn+o(n)$ proves~\eqref{eq:local-edge}.

There is consequently no edge from $A_{\rm typ}$ to
$A_{\rm typ}\cup J$, since $1/2>\beta$. The neighbours of a vertex
in $A_{\rm typ}$ give $|B_{\rm typ}|\ge(\alpha-o(1))n$. The mean
identity and $(1-\alpha)(\alpha-1/2)=\alpha(1/2-\beta)$ then give
$|A_{\rm typ}|\ge(1-\alpha-o(1))n$. Since the two sets are disjoint,
these bounds prove the stated sizes and $|J|=o(n)$.
\end{proof}

\subsection{Equality in the weighted theorem}

We again write $|I|$ for the mass of $I$. The three possible degrees
at equality give precisely two types of weighted graph.

\begin{corollary}\label{cor:weighted-equality}
A weighted graph is feasible with $m=1/2$ if and only if its vertices
can be partitioned into sets $A,B$ such that all cross weights
are one, all weights within $A$ are zero and one of the following holds.
\begin{enumerate}
\item[(i)] $|A|=|B|=1/2$ and $W_{ij}=0$ for $i,j\in B$.
\item[(ii)] $|A|=1-\alpha$, $|B|=\alpha$ and
$\sum_{j\in B}x_jW_{ij}=\gamma$ for every $i\in B$.
\end{enumerate}
\end{corollary}

\begin{proof}
In (i) the support is bipartite and every degree is $1/2$.
In (ii) the degrees on $A,B$ are $\alpha,\beta$, respectively.
Their mean is $1/2$ and any walk has at most $k$ positions in $A$,
so its weight is at most $k\alpha+(k+1)\beta=y$.

Conversely, apply Theorem~\ref{thm:stable} to the constant sequence
given by a feasible graph with $m=1/2$. Positivity of the masses gives
$d_i\in\{\alpha,\beta,1/2\}$ for every $i$. First suppose that the
class $A$ of degree $\alpha$ is nonempty. If $i\in A$ and $i\sim j$
with $d_j\ge1/2$, then $|N(i)\cap N(j)|\ge d_i+d_j-1>0$.
Alternating $i,j$ for $2k$ positions and closing through a common
neighbour gives a walk of weight at least
$k(\alpha+1/2)+\beta>y$. This also rules out $i=j$.
Thus all neighbours of $A$ lie in the class $B$ of degree $\beta$,
so $|B|\ge\alpha$. The mean gives
\[
 (\alpha-1/2)|A|=(1/2-\beta)|B|,\qquad
 |A|=\frac{1-\alpha}{\alpha}|B|.
\]
Hence $|A|+|B|\le1$ forces $|B|=\alpha$ and $|A|=1-\alpha$.
Every vertex in $A$ has degree $|B|$ and only sees $B$, so all cross
weights equal one. The internal weighted degree of every vertex in
$B$ is $\beta-(1-\alpha)=\gamma$, giving (ii).

If no degree equals $\alpha$, the mean forces every degree to be
$1/2$. A loop or triangle would give a closed walk of length $r$
and weight $r/2>y$, by repeating the loop or inserting $k-1$ trips
along a triangle edge and back. For any support edge, the two
neighbourhoods are therefore disjoint independent sets, each of
mass at least $1/2$. They partition the vertices into two sets of
mass $1/2$. All cross weights must be one to realise the degrees,
giving (i).
\end{proof}

\section{The exact bound from degree concentration}\label{sec:local}

We return to simple graphs, so $|I|$ denotes cardinality.
Throughout this section let $G$ range over a sequence of graphs with
$n\to\infty$, $e(G)=m_n$ and $D_r(G)\le t_n$. Since $t_n=yn+O(1)$,
we may use the sets $A_{\rm typ},B_{\rm typ}$ of
Proposition~\ref{prop:concentrate}. Our first aim is to show that
$D_r(G)=t_n$. We impose no restriction on the rounding error in
this step.

\subsection{The partition and the cost of missing edges}

Write $d_i=d_G(i)$ and $d_X(i)=|N_G(i)\cap X|$. Put
\[
 B=\bigcup_{i\in A_{\rm typ}} N_G(i),\qquad A=V(G)\setminus B,
 \qquad a=|A|,\quad b=|B|,\quad M=ab-e_G(A,B).
\]
Since $A_{\rm typ}$ is independent, it lies in $A$. The degree of
any member of $A_{\rm typ}$ gives $b\ge(\alpha-o(1))n$, while
$b\le n-|A_{\rm typ}|=(\alpha+o(1))n$. Thus $b=(\alpha+o(1))n$,
$|A\setminus A_{\rm typ}|=o(n)$ and $M=o(n^2)$, as each vertex of
$A_{\rm typ}$ misses only $o(n)$ vertices of $B$. Every $i\in B$
has a neighbour in $A_{\rm typ}$. If $d_i\ge(\beta-\gamma/2)n$,
apply~\eqref{eq:local-edge} to that edge. In either case
\begin{equation}\label{eq:local-max}
                  \max_{i\in B}d_i\le(\beta+o(1))n .
\end{equation}

Every edge in $A$ has an end of degree at most $(3\alpha+\beta)n/4$.
Otherwise the sum would exceed the bound in~\eqref{eq:local-edge}.
Each such end misses at least $(\alpha-\beta)n/8$ vertices of $B$
for large $n$, so there are at most $8M/((\alpha-\beta)n)$ such
vertices. Since every vertex in $A$ has all its neighbours in $A$
confined to $A\setminus A_{\rm typ}$, it follows that
\begin{equation}\label{eq:local-internal}
 e(G[A])\le\frac{8M}{(\alpha-\beta)n}|A\setminus A_{\rm typ}|=o(M).
\end{equation}
Here and below $o(M)$ denotes a quantity bounded in absolute value
by $\varepsilon_n M$ for some $\varepsilon_n\to0$, also when $M=0$.

\paragraph{Completing an edge to a cycle.}
Let $\mu_0=2m_n/b-a=(\beta+o(1))n$. We will use those vertices of $B$
adjacent to all but a small fraction of $A$.
More precisely, put
\[
 \theta=\left(\frac1n+\frac M{n^2}+
       \frac1n\max_{i\in B}(d_i-\mu_0)_+\right)^{1/2},\qquad
 B_0=\{i\in B:a-d_A(i)\le\theta n\}.
\]
Then $\theta=o(1)$ by~\eqref{eq:local-max}. Write $g=|B_0|$ and
$h=b-g$. Counting the missing edges incident with $B\setminus B_0$
gives $h\le M/(\theta n)\le\theta n$.

Take any $k+1$ vertices of $B_0$ containing an edge. They have at
least $a-(k+1)\theta n$ common neighbours in $A$. Among these
neighbours choose the $k$ with smallest values of $b-d_B(i)$.
The average of these $k$ values is at most the average over all
common neighbours, and $\sum_{i\in A}(b-d_B(i))=M$. The chosen
vertices therefore have total degree at least
\begin{equation}\label{eq:local-A}
                    kb-\frac{kM}{a-(k+1)\theta n}.
\end{equation}
Order the $k+1$ vertices with the ends of the given edge first and
last. Inserting the chosen vertices of $A$ in the $k$ gaps and
closing by the given edge produces a simple $r$-cycle.

\paragraph{The mean degree in $B_0$.}
Counting degrees in $A$ and using~\eqref{eq:local-internal} gives
\[
 \sum_{i\in B}d_i=2m_n-ab+M-2e(G[A])=b\mu_0+M-o(M).
\]
Our choice of $\theta$ ensures that deleting $B\setminus B_0$
reduces the sum of $d_i-\mu_0$ by at most $h\theta^2 n\le\theta M$.
Since $g\le b$, we obtain
\begin{equation}\label{eq:local-mean}
 \mu:=\frac1g\sum_{i\in B_0}d_i\ge\mu_0+(1-o(1))M/b,\qquad
 \mu=(\beta+o(1))n ,
\end{equation}
where the second assertion also uses~\eqref{eq:local-max}.

Put $C=\max_{i\in B_0}d_i$ and $\Delta=C-\mu$. The following
estimate accounts simultaneously for the missing cross edges and
the difference between the maximum and mean degrees on $B_0$.

\begin{lemma}\label{lem:local-bound}
Let $G$ have $n$ vertices, $m_n$ edges and $D_r(G)\le t_n$ along a
sequence with $n\to\infty$. Use the partition and notation above.
If $T$ consists of $k-1$ vertices of largest degree in $B_0$,
then $G[B_0\setminus T]$ contains an edge $uv$ with
\begin{equation}\label{eq:one-edge}
                      d_u+d_v\ge2\mu-o(1)\Delta .
\end{equation}
Moreover,
\begin{equation}\label{eq:local-slack}
 D_r(G)\ge F_n(b)+
 \left(\frac{\kappa}{1-\alpha}-o(1)\right)\frac Mn
 +(1-o(1))\Delta .
\end{equation}
Consequently $D_r(G)=t_n$ for all sufficiently large terms,
$M=O(n)$ and $\Delta=O(1)$.
\end{lemma}

\begin{proof}
Write $z_i=d_i-\mu$ for $i\in B_0$. After removing a vertex of
degree $C$ in $T$, the remaining $g-1$ deviations average
$-\Delta/(g-1)$. As $T$ contains the largest deviations,
\[
 \left(1-\frac{k-2}{g-1}\right)\Delta
       \le\sum_{i\in T}z_i\le(k-1)\Delta .
\]
Put $H=G[B_0\setminus T]$. For $i\in V(H)$ we have
\[
 d_i-a-h-|T|\le d_H(i)\le d_i-a+\theta n,
 \qquad d_H(i)=z_i+\mu-a+O(\theta n+h+k).
\]
Since $\mu-a=(\gamma+o(1))n$ and $\sum_{i\in V(H)}z_i=-\sum_{i\in T}z_i$,
summing gives $2e(H)=(\gamma+o(1))n|V(H)|=\Omega(n^2)$.
Also $\sum_{i\in B_0}|z_i|=2\sum_{i\in B_0}(z_i)_+\le2g\Delta$.
Thus
\begin{align*}
 \sum_{uv\in E(H)}(z_u+z_v)
 &=\sum_{i\in V(H)}d_H(i)z_i\\
 &=\sum_{i\in V(H)}z_i^2-(\mu-a)\sum_{i\in T}z_i
   +O\left((\theta n+h+k)\sum_{i\in V(H)}|z_i|\right)\\
 &\ge -o(n^2)\Delta .
\end{align*}
Averaging over the edges proves~\eqref{eq:one-edge}, including
the case $\Delta=0$.

The set $T\cup\{u,v\}$ has degree sum at least
$(k+1)\mu+(1-o(1))\Delta$. Completing it to a cycle by
\eqref{eq:local-A} and using~\eqref{eq:local-mean} gives
\begin{align*}
 D_r(G)&\ge kb+(k+1)\mu_0+(1-o(1))\Delta\\
 &\qquad+\left(\frac{(k+1)(1-o(1))}{b}
              -\frac{k}{a-(k+1)\theta n}\right)M .
\end{align*}
The first two terms sum to $F_n(b)$. The coefficient of $M$,
multiplied by $n$, tends to $(k+1)/\alpha-k/(1-\alpha)
=\kappa/(1-\alpha)$ by~\eqref{eq:kappa}. This proves~\eqref{eq:local-slack}.
The coefficients of $M/n$ and $\Delta$ are eventually positive
and bounded away from zero.
Since $t_n-1<yn<F_n(b)$ by~\eqref{eq:round} and $D_r(G)\le t_n$,
integrality gives $D_r(G)=t_n$, and the two remaining bounds follow.
\end{proof}

\subsection{Recovering the partition}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rigid}]
Lemma~\ref{lem:local-bound} rules out $D_r(G)<t_n$ for arbitrarily
large $n$. In particular the construction for $E_n\ge0$ in
Section~\ref{sec:obstruction} is extremal. It remains to prove
\textup{(i)}$\Rightarrow$\textup{(ii)} when $E_n<0$.

Restrict the sequence to such orders. By~\eqref{eq:threshold},
\eqref{eq:local-slack} and $F_n(b)>yn$,
\begin{equation}\label{eq:boundary}
 \left(\frac{\kappa}{1-\alpha}-o(1)\right)\frac Mn
 +(1-o(1))\Delta\le\tau_n\le\kappa+O_r(1/n).
\end{equation}
Thus $M\le a+o(n)$ and $\Delta\le\kappa+o(1)<1/2$.
Let $W=\{i\in B_0:d_i=C\}$. Since each vertex of $B_0\setminus W$
contributes at least one to $\sum_{i\in B_0}(C-d_i)=g\Delta$,
\[
 |W|\ge(1-\kappa-o(1))g.
\]
In particular $2|W|-g=\Omega(n)$. Every vertex of $W$ has at least
$C-a-h=(\gamma+o(1))n$ neighbours in $B_0$, and each vertex of $B_0$
has at most $C-a+\theta n=(\gamma+o(1))n$ neighbours there.
Subtracting the sum of the internal degrees of $B_0\setminus W$
from that of $W$, both measured in $G[B_0]$, yields
\[
 2e(G[W])\ge \gamma n(2|W|-g)-o(n^2)=\Omega(n^2).
\]
Consequently we can choose $k+1$ vertices of $W$ containing an
edge even after excluding any $o(n)$ vertices.

Let $u$ count the vertices of $A$ adjacent to all of $B$.
The distinction between $u\ge k$ and $u<k$ matters when $\tau_n$
approaches $\kappa$. We consider each case along a subsequence
on which it occurs.

\paragraph{Case 1. At least $k$ vertices of $A$ see all of $B$.}
Complete $k+1$ vertices of $W$ containing an edge to an $r$-cycle
using $k$ such vertices of $A$. Since $C\ge\mu\ge\mu_0$
by~\eqref{eq:local-mean},
\[
 t_n\ge kb+(k+1)C\ge F_n(b)>yn>t_n-1 .
\]
The middle integer equals $t_n$, so $b$ is admissible and $C=c_b$.
Replace one of the $k-1$ vertices outside the chosen edge by any
vertex $i\in B\setminus B_0$. The resulting cycle gives
$kb+kC+d_i\le t_n$. Hence $d_i\le C$ throughout $B$.

Counting degrees in $B$ gives
\[
 M+\sum_{i\in B}(C-d_i)=L_b+2e(G[A]).
\]
Using~\eqref{eq:local-internal}, $M=O(n)$ and~\eqref{eq:admissible-est},
we get $M\le b/(k+1)+o(n)$. It follows that $u\ge a-M=\Omega(n)$
and every vertex of $A$ has at least $|W|-M=\Omega(n)$ neighbours
in $W$.

If $x\in A$ had $d_x>b$, then $d_A(x)\le|A\setminus A_{\rm typ}|=o(n)$
would imply that $x$ misses only $o(n)$ vertices of $W$. Choose
$k+1$ neighbours of $x$ in $W$ containing an edge. Completing them
with $x$ and $k-1$ other vertices of $A$ adjacent to all of $B$
would give degree sum greater than $t_n$. Thus $d_x\le b$ on $A$.

Suppose now that $xy$ is an edge of $A$. Close it by a path from
$y$ to $x$ alternating internally between $k$ vertices of $W$ and
$k-1$ vertices of $A\setminus\{x,y\}$ adjacent to all of $B$.
The first and last internal vertices can be chosen distinctly
since $k\ge2$ and both ends have linearly many neighbours in $W$.
The cycle bound gives
\[
 d_x+d_y+(k-1)b+kC\le t_n,\qquad d_x+d_y\le b+C .
\]
Consequently
\[
 L_b=\sum_{i\in A}(b-d_i)+\sum_{i\in B}(C-d_i)\ge b-C,
\]
contrary to $J_b<0$ by~\eqref{eq:Jmax}. Thus $A$ is independent,
as required.

\paragraph{Case 2. Fewer than $k$ vertices of $A$ see all of $B$.}
We have $a-u\le M\le a+o(n)$, so $M=a+o(n)$ and~\eqref{eq:boundary}
gives $\Delta=o(1)$. After counting one missing edge at each of the
$a-u$ vertices that miss any, only $o(n)$ omissions remain. Thus
each vertex of $A$ has at least $b-o(n)$ neighbours in $B$.
By~\eqref{eq:local-edge}, $A$ is independent since $2\alpha>\alpha+\beta$.
All but $o(n)$ vertices of $A$ have degree $b-1$, and
$|B\setminus W|\le h+g\Delta=o(n)$.

Any $k+1$ vertices of $W$ containing an edge have $a-o(n)$ common
neighbours in $A$. Complete them to a cycle using all $u$ vertices
of degree $b$ in $A$ and $k-u$ of degree $b-1$. By~\eqref{eq:local-mean},
\begin{align*}
 t_n-u&\ge k(b-1)+(k+1)C\\
      &\ge F_n(b)-k+(k+1)(1-o(1))M/b\\
      &\ge yn+\kappa-o(1)\ge t_n-o(1),
\end{align*}
where we used~\eqref{eq:kappa} and~\eqref{eq:boundary}. Integrality
forces $u=0$ and $t_n=k(b-1)+(k+1)C$. In particular $C=c_{b-1}$.

Suppose $v\in B$ has $d_v>C$. Take any neighbour $x\in A$ of $v$,
which exists by the definition of $B$. Choose distinct
$v_1,\ldots,v_k\in W$ with $v_1\sim v$ and $v_k\sim x$.
This is possible since $d_B(v)\ge d_v-a\ge(\gamma-o(1))n$,
$d_B(x)=b-o(n)$ and $|B\setminus W|=o(n)$. Insert $k-1$ distinct
vertices of degree $b-1$ from $A\setminus\{x\}$ in the gaps between
successive $v_i$. The $v_i$ have $a-o(n)$ common neighbours in $A$,
so these choices are available. Closing through $x,v$ gives
\[
 d_v+d_x+kC+(k-1)(b-1)\le t_n,\qquad d_v-C\le b-1-d_x .
\]
Thus every degree-$(b-1)$ vertex in $A$ misses $v$. Each misses
exactly one vertex of $B$, so at most one vertex of $B$ has degree
above $C$. Its excess, if any, is at most the deficit at a single
neighbour in $A$. Summing gives
\[
 2m_n\le a(b-1)+bC,
\]
which says $J_{b-1}\ge0$, contradicting~\eqref{eq:Jmax}.
This excludes Case 2 and completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Section~\ref{sec:construction} gives $f(n,r)\le U_n$. Suppose that
for arbitrarily large $n$ there is a graph of size $m_n$ with
$D_r(G)\le U_n-1\le t_n$. Lemma~\ref{lem:local-bound} gives
$D_r(G)=t_n$ eventually, forcing $U_n=t_n+1$.
By~\eqref{eq:tiny}, $\tau_n=O_r(1/n)$, so~\eqref{eq:threshold}
gives $E_n<0$. Theorem~\ref{thm:rigid} yields an admissible $b$,
contradicting $U_n=t_n+1$.
\end{proof}

\section{Weighted extremal graphs}\label{sec:structure}

We begin the proof of Theorem~\ref{thm:stable}. Recall from
Section~\ref{sec:transfer} that $d=Wx$, $m=x^\top Wx$ and that
feasibility means that every closed walk of length $r=2k+1$ has
weight at most $y$. We count positions throughout, so a vertex
occurring several times contributes its degree at every occurrence.
We write $N(I)$ for the union of the support neighbourhoods of the
vertices in $I$, and $|I|$ for the mass $\sum_{i\in I}x_i$.

We adapt the finite optimisation and the merging of minimum-degree
vertices from the triangle argument in~\cite{Davis}. To obtain
stability we perturb the objective by a function of the degrees.
The main step for longer walks is Lemma~\ref{lem:rows}. It compares
an arbitrary list of vertices with a single walk attaining equality.
We use this comparison to describe the edges of maximum degree sum.

\subsection{The perturbed maximisers}

Suppose Theorem~\ref{thm:stable} fails. Put $\Phi=\sum_i x_i\phi(d_i)$
and consider a sequence of optimisation problems, each with objective
\begin{equation}\label{eq:objective}
                        m+\epsilon\Phi,\qquad \epsilon\downarrow0.
\end{equation}
In each problem we maximise over feasible weighted graphs with a
given upper bound on the number of vertices. For each order we initially allow
zero masses and impose the walk constraints on the entire support
of $W$. The feasible set is compact, since a violation requires
both positive entries along a fixed walk and a strict inequality
on its weight, which are open conditions. Choose a maximiser of smallest
order. All its masses are positive, since deleting a zero-mass vertex
preserves the other degrees and the objective.

If some feasible graph has mean $m_0>1/2$, use its order as the
bound throughout. Since $\phi$ is bounded, every maximiser satisfies
$m\ge m_0-O(\epsilon)$. Otherwise all feasible means are at most
$1/2$. Failure of the stability assertion then gives a constant
$c>0$ and, for each $\epsilon$, a feasible graph with
$m\ge1/2-\epsilon^2$ and $\Phi\ge c$. Use its order as the bound.
For the maximiser we have $m+\epsilon\Phi\ge1/2-\epsilon^2+\epsilon c$,
so $m\to1/2$ and $\Phi\ge c-\epsilon$.

Thus, after taking a subsequence, our maximisers satisfy one of
\begin{equation}\label{eq:alternatives}
 m\to m_*>1/2,\qquad\text{or}\qquad
 m\to1/2\ \text{ and }\ \liminf\Phi>0 .
\end{equation}
We suppress the sequence index and write $\Omega(1)$ for a positive
lower bound independent of it. We may pass to further subsequences
to ensure convergence of bounded scalar parameters and discard
finitely many initial terms whenever necessary.

\subsection{The minimum vertex and the maximum edge sum}

Write
\[
 D=\max_i d_i,\quad L=\min_i d_i,\quad
 D+P=\max_{i\sim j}(d_i+d_j),\quad z=D+P-1 .
\]
Call an edge of degree sum $D+P$ a \emph{top edge}. We have
$D\ge P\ge L$, since a vertex of degree $D$ has a neighbour.
We will show that every top edge has an end of degree $D$.
Averaging over ordered adjacent pairs with weights $x_iW_{ij}x_j$
gives
\[
 D+P\ge\frac{2\sum_i x_i d_i^2}{m}
      =2m+\frac{2}{m}\sum_i x_i(d_i-m)^2 .
\]
Hence $z=\Omega(1)$. Indeed, in the second alternative
of~\eqref{eq:alternatives}, vanishing variance along any subsequence
would imply $\Phi\to0$ there, since $\phi(1/2)=0$ and $\phi$ is
Lipschitz on $[0,1]$.

For every top edge $ij$,
\[
 |N(i)\cap N(j)|\ge d_i+d_j-1=z .
\]
Alternate between $i$ and $j$ for $2k$ positions and complete the
walk through any common neighbour $l$. Feasibility gives
\begin{equation}\label{eq:priorbound}
 k(D+P)+L\le k(D+P)+d_l\le y .
\end{equation}

We also have $P-L=\Omega(1)$. Otherwise take a subsequence with
$P-L\to0$. Then $(k+1)P\le y-kD+o(1)$ by~\eqref{eq:priorbound}.
All neighbours of a vertex $i$ of degree $D$ have degrees at most
$P$. Splitting the mean according to the entries of row $i$ gives
\begin{align*}
 m&\le DP+(1-D)D
 \le\frac{(k+1+y)D-rD^2}{k+1}+o(1)\\
 &=\frac12-\frac{r}{k+1}(D-\alpha)^2+o(1).
\end{align*}
Since $m\ge1/2-o(1)$, this forces $D\to\alpha$ and
$DP+(1-D)D\to1/2$, whence $P,L\to\beta$. Moreover,
\[
 DP+(1-D)D-m=
 \sum_j x_j\big[W_{ij}(P-d_j)+(1-W_{ij})(D-d_j)\big]\to0.
\]
Both summands in brackets are nonnegative. With $K$ a Lipschitz
constant for $\phi$, the same splitting gives
\[
 \Phi\le D\phi(P)+(1-D)\phi(D)+K\big(DP+(1-D)D-m\big)\to0 .
\]
This contradicts~\eqref{eq:alternatives}.

\paragraph{Merging the minimum vertices.}
Merge all vertices of degree $L$ into one vertex of their combined
mass. For each outside vertex use the average of the old entries
with weights proportional to the masses in the merged class. Use
the average over two independent draws from this class for the new
diagonal entry. The merged vertex has degree $L$, and all outside
degrees and the objective are unchanged. A new edge has degree sum at
most $D+L\le D+P$. In any walk visiting the merged vertex, delete
one such occurrence and pair the remaining $2k$ positions
consecutively along the resulting path. The walk has weight at
most $L+k(D+P)\le y$, even if the merged vertex occurs several
times. All other walks are unchanged. Since the maximiser has
smallest possible order, it has a unique vertex of degree $L$,
which we denote by $Z$.

\subsection{Moving degree to the minimum vertex}

A walk is \emph{tight} if its weight equals $y$. We first describe
two changes of the matrix with the masses held fixed. For an edge
$ij$ we specify the rate of change of $x_ix_jW_{ij}$ if $i\ne j$,
and of $x_i^2W_{ii}/2$ for a loop. Increasing this quantity at rate one
increases $x_ld_l$ at rate one at each end $l$, counting both ends
of a loop.

\begin{enumerate}
\item For $l\ne Z$ choose $j$ with $W_{lj}>W_{Zj}$, possible since
$d_l>L$. Decrease $lj$ and increase $Zj$ at the same rate in these
units. The net effect is to transfer the chosen amount from
$x_ld_l$ to $x_Zd_Z$, leaving the other weighted degrees unchanged.
For $j=l$ the decrease of the loop at $l$ removes two units at
$l$ and the increase of $Zl$ restores one there. For $j=Z$ the
decrease of $lZ$ removes one unit at $Z$ and the increase of its
loop adds two. Thus the same transfer works also in these cases.
\item To increase $d_Z$ alone, increase the loop if $W_{ZZ}<1$.
Otherwise $L<1$ gives some $l\ne Z$ with $W_{Zl}<1$. Increase $Zl$
and transfer the resulting increase at $l$ to $Z$ by the first
operation. More explicitly, to increase $x_Zd_Z$ by one unit,
increase the edge $Zl$ by half a unit and transfer the half-unit
received by $l$ to $Z$.
\end{enumerate}
All these changes respect the entry bounds for small positive times.
So does any nonnegative linear combination of them, since at a
boundary entry the permitted rates all have the same weak sign.
Only edges incident with $Z$ may be added to the support.

We claim that
\begin{equation}\label{eq:topid}
                         k(D+P)+L=y .
\end{equation}
Indeed, if the left side were strictly smaller, we could increase
$d_Z$ alone. At the old degrees any walk through $Z$, even one using
a newly added edge, has weight at most $L+k(D+P)$ by the same
pairing argument as in the merger. As there are only finitely many
walks at this order, a sufficiently small increase would preserve
feasibility. It would improve~\eqref{eq:objective}, since
$1+\epsilon\phi'(L)>0$ for small $\epsilon$. This proves the claim.

Recall that every top edge has common neighbours of total
mass at least $z$. By~\eqref{eq:priorbound} and~\eqref{eq:topid},
any such neighbour has degree at most $L$. Thus every top edge
has $Z$ as its unique common neighbour. In particular $x_Z\ge z$.
Since $D+L<D+P$, no top edge contains $Z$. A top loop is also
impossible, as its vertex would be a common neighbour of its ends.

\paragraph{A first variation.}
Write $W_i$ for row $i$ viewed as a function on the vertices,
$\mathbf e_i$ for the $i$th unit vector and $f(C)$ for the sum of
$f$ over the positions of $C$. We now vary both the masses
and the matrix. It suffices to check the first derivative on
walks that are already tight.

\begin{lemma}[First variation]\label{lem:variation}
Every tight walk through $Z$ visits $Z$ exactly once. Deleting that
position and pairing the remaining positions consecutively gives
$k$ top edges. If edges are added to the support only at $Z$, every
walk using a new edge has weight strictly less than $y$ when
evaluated at the original degrees.

Let $\sum_l\xi_l=0$ and let $\dot W$ be symmetric. Suppose that for
all sufficiently small $t>0$ the matrix $W+t\dot W$ has entries
in $[0,1]$ and adds support only at $Z$. Put $h=\dot W x$ and
$K=\|\phi\|_\infty+\|\phi'\|_\infty$, with both norms taken on
$[0,1]$. If $(W\xi+h)(C)\le0$ for every tight walk $C$, then
\begin{equation}\label{eq:direction}
 \xi\cdot d+\tfrac12 x\cdot h
 \le \frac{\epsilon K}{2}
       \left(\|\xi\|_1+\sum_l x_l|h_l|\right).
\end{equation}
\end{lemma}

\begin{proof}
In the enlarged support each new edge has original degree sum at
most $D+L<D+P$. Delete an occurrence of $Z$ from any walk through
$Z$ and pair the remaining $2k$ positions consecutively.
Their total weight is at most $k(D+P)=y-L$ by~\eqref{eq:topid}.
Equality requires every pair to be an original top edge. In that
case $Z$ occurs only once, and the two positions flanking $Z$ are
top endpoints. Both were already adjacent to $Z$, since $Z$ is the
common neighbour of every top edge. Thus equality is possible only
for an original walk, proving the first assertions.

At the fixed order under consideration put
\[
 x(t)=x+t\xi,\qquad W(t)=\frac{W+t\dot W}{1+bt^2},\qquad
 b=\frac{r}{y}\|\dot W\xi\|_\infty .
\]
For all sufficiently small $t>0$, the masses are positive and sum
to one, and the matrix entries lie in $[0,1]$. The degree vector is
\[
 d(t)=\frac{d+t(W\xi+h)+t^2\dot W\xi}{1+bt^2}.
\]
On any original tight walk the numerator sums to at most
$y+t^2r\|\dot W\xi\|_\infty=y(1+bt^2)$. Every other walk that
can occur has weight strictly less than $y$ at the original degrees,
by the first part of the proof. There are only finitely many such
walks, so the perturbation is feasible for all sufficiently small
$t>0$.

The first derivatives at zero are
\[
 \dot d=W\xi+h,\qquad \dot m=2\xi\cdot d+x\cdot h,\qquad
 \dot\Phi=\sum_l\xi_l\phi(d_l)+\sum_l x_l\phi'(d_l)\dot d_l .
\]
Since $\sum_l x_l|(W\xi)_l|\le\|\xi\|_1$, this gives
\[
 |\dot\Phi|\le K\left(\|\xi\|_1+\sum_l x_l|h_l|\right).
\]
Maximality gives $\dot m+\epsilon\dot\Phi\le0$ and hence
\eqref{eq:direction}. Both $b$ and the allowable step size may
depend on the order and the individual masses. The derivative
bound is uniform, since $K$ depends only on $r$.
\end{proof}

\paragraph{Testing a list of vertices.}
For a top edge $ij$ put
\[
                         b^{ij}=W_i+W_j-\mathbf1 .
\]
The entries of $b^{ij}$ off $Z$ are nonpositive and $x\cdot b^{ij}=z$.
To realise $h=b^{ij}$ in Lemma~\ref{lem:variation}, transfer
$-x_l b^{ij}_l$ from each $l\ne Z$ to $Z$, then increase $x_Zd_Z$
alone by $z$. The resulting rate at $Z$ is
$z-\sum_{l\ne Z}x_l b^{ij}_l=x_Z b^{ij}_Z$.

\begin{lemma}\label{lem:rows}
For all sufficiently late terms the following holds for every nonempty
list $v_1,\ldots,v_s$ of vertices, allowing repetitions. If their
average degree is at least $(D+P)/2$, there is a tight walk $C$ with
\[
                       \sum_{h=1}^s W_{v_h}(C)>sr/2.
\]
\end{lemma}
\begin{proof}
Fix a top edge $ij$. Put $a=s^{-1}\sum_{l=1}^s\mathbf e_{v_l}$
and take $\xi=2a-\mathbf e_i-\mathbf e_j$, $h=b^{ij}$. Then
\[
 \dot d=2Wa-\mathbf1,\qquad
 \dot m=2(2a\cdot d-D-P)+z\ge z .
\]
If the conclusion failed, $\dot d(C)\le0$ for every tight walk $C$.
Since $\|\xi\|_1\le4$ and $\|h\|_\infty\le1$, inequality~\eqref{eq:direction}
would give $z\le\dot m\le5K\epsilon$, with $K$ as in
Lemma~\ref{lem:variation}. This contradicts $z=\Omega(1)$ uniformly
over all lists.
\end{proof}

\subsection{Structure of the top edges}

\begin{proposition}\label{prop:structure}
For all sufficiently late terms there are disjoint nonempty sets $S,R$
of degrees $D,P$ respectively. Their union is the set of endpoints of
top edges and contains every vertex of degree $D$. All top edges join
$S$ to $R$. Write
\[
 U=N(S)\setminus\{Z\},\qquad V=N(R)\setminus\{Z\}.
\]
Then $U,V$ are disjoint, $R\subseteq U$, $S\subseteq V$, and every
vertex of $U$ has degree at most $P$. Moreover
\[
 d_i+d_j\le P+L\quad(i\sim j,\ i,j\in U),\qquad
 d_i+d_j\le D+L\quad(i\sim j,\ i,j\in V).
\]
\end{proposition}

\begin{proof}
Put $A=\{i:d_i=D\}$. Say that a vertex \emph{sees} a position if it
is adjacent to the vertex there. An edge sees a position if at least
one of its ends does. We always count positions with multiplicity.
The number of positions seen by $i$ on $C$ is at least $W_i(C)$.

\paragraph{How many positions can a maximum vertex see?}
For $i\in A$ put $B_i=\max_{j\sim i}d_j$. Suppose $i$ sees at least
$k+1$ positions of a tight walk $C$. Two of these are consecutive.
Close their edge through $i$ and insert $k-1$ trips from $i$ to a
neighbour of degree $B_i$ and back. This is a walk of length $r$
even if some chosen vertices coincide. It has weight at most $y$,
whereas $C$ has weight $y$. Cancelling the two chosen positions
shows that the other $2k-1$ positions of $C$ have degree sum at least
\[
                              kD+(k-1)B_i .
\]
This is also an upper bound. Choose $k-1$ further seen positions,
which exist by hypothesis. Their degrees are at most $B_i$ and
the other $k$ degrees are at most $D$. Equality forces all these
bounds to be attained.

The equality also identifies $B_i$ from the degrees on $C$ alone.
The $k$ positions bounded by $D$ have degree $D$, the $k-1$ further
seen positions have degree $B_i$, and the two positions we kept
at the start have degrees at most $B_i$. Since $k\ge2$, the
$(k+1)$st largest degree on $C$, counting multiplicities, is $B_i$.

We next show that $i$ sees at most $k+1$ positions on any
tight walk. It suffices to consider the situation above.
When $B_i<D$, none of the $k$ positions of degree $D$ just found
can be seen by $i$. When $B_i=D$, the equality argument applies
to \emph{every} consecutive seen pair and shows that all positions
outside the pair have degree $D$. There is at least one position
of smaller degree, since $D\ge(1+z)/2>1/2$ and $y<r/2$. Deleting
such a position leaves a path on $2k$ positions with no two
consecutive positions seen by $i$. Pairing along this path bounds
the number seen on it by $k$, as required.

Apply Lemma~\ref{lem:rows} to any two vertices in $A$. Together
they see more than $2k+1$ positions on a single tight walk, counting
the contributions of the two vertices separately. Each must see
$k+1$ positions. The common median on that walk shows that their
values of $B_i$ agree.

\paragraph{Every top edge has a maximum endpoint.}
Fix a top edge $uv$ and a maximum vertex $i$. Apply
Lemma~\ref{lem:rows} to the list $i,i,u,v$. Repeating $i$ ensures
that on the resulting tight walk it sees as many positions as
possible. Indeed, let $a$ count the positions seen by $i$, and let
$b$ be the sum of the counts for $u$ and $v$. Only $Z$ can be
counted by both $u$ and $v$, and it occurs at most once. Hence
\[
                   2a+b>2r,\qquad a\le k+1,\qquad b\le r+1 .
\]
It follows that $a=k+1$ and $b\ge r$. By the equality argument,
at least $k$ positions have degree $D$. If neither $u$ nor $v$
had degree $D$, both would have degree greater than $P$. Neither
could then see any position of degree $D$, so $b\le r-k+1<r$.

Thus every top edge has endpoint degrees $D,P$. A maximum vertex
on such an edge has $B_i=P$. By the common median argument the
same holds for every maximum vertex, so all of them are top
endpoints.

\paragraph{Matching the ends of two top edges.}
Let $F$ be the graph on the top endpoints whose edges are exactly
the top edges. We show that for any two edges $e,f$ of $F$ one
can pair their endpoints bijectively so that each matched pair
is joined by a walk of length two in $F$. Such a walk may return
to its starting vertex.

Apply Lemma~\ref{lem:rows} to the four endpoints of $e,f$, keeping
repetitions. On the resulting tight walk $C$, these endpoints
together see more than $2r$ positions. Each edge contributes at
most one count per position except at $Z$, where it contributes
two. Consequently $Z$ occurs on $C$. Of the $2r$ pairs consisting
of a listed edge and a position, at most one is missed, since the
total count equals $2r+2$ minus the number missed.

Delete $Z$ and pair the remaining positions consecutively. The
$k$ pairs are top edges. As $k\ge2$, some pair $pq$ has both its
positions seen by each of $e,f$. Write $e=uv$. Each of $p,q$ sees
exactly one of $u,v$, since only $Z$ sees both. They see different
ends, since a common neighbour of $p,q$ would also have to be $Z$.
Relabel so that $u\sim p$ and $v\sim q$. Now
\[
             (d_u+d_p)+(d_v+d_q)=2(D+P).
\]
Neither summand exceeds $D+P$, so both $up$ and $vq$ are edges of
$F$. The same argument matches the ends of $f$ to $p,q$ by edges
of $F$. Pairing through $p$ and through $q$ proves the assertion.
The argument treats the ends of the two listed edges as
separate occurrences. It therefore also works if $e,f$ share
an endpoint or are the same edge.

\paragraph{The two sides of the top edges.}
There is no closed walk of length five in $F$. Indeed, degrees
along any walk in $F$ alternate between $d$ and $D+P-d$, where
$d$ is the initial degree. On a closed walk of odd length they
must all equal $(D+P)/2$. Inserting $k-2$ trips along one edge
and back into a closed walk of length five would now give an
$r$-walk of weight $r(D+P)/2>y$.

Fix an edge $ij$ of $F$ with $d_i=D$ and $d_j=P$. Let $S$ consist
of the vertices reachable from $i$ by a walk of length two in $F$,
and define $R$ in the same way from $j$. In particular $i\in S$
and $j\in R$. By the matching just proved, every top endpoint
belongs to at least one of these sets. An endpoint in both would
give a walk of length four from $i$ to $j$, which the edge $ji$
would close to a forbidden walk of length five. Thus $S,R$ are
disjoint. Their degrees are $D,P$ respectively. An edge of $F$
inside $S$ would likewise give a closed walk of length five by
using the two walks from $i$ to its ends. The same holds for $R$.
This constructs the two sides even when $D=P$.

Any two vertices on the same side have a common neighbour in $F$.
To see this, take one incident top edge at each and match the ends
of these two edges as above. Every walk of length two in $F$
has both ends on the same side, so the prescribed vertices are
matched to one another. The middle vertex is the desired neighbour.
It follows that $S$ and $R$ are independent even in the full
support graph. If $u,v$ on one side were adjacent, possibly with
$u=v$, a common neighbour $a$ in $F$ would make $v\ne Z$ a common
neighbour of the top edge $ua$. This is impossible.

\paragraph{The two neighbourhoods.}
For $a\in S$ and $b\in R$, take a neighbour $a'\in S$ of $b$ and
a common neighbour $b'\in R$ of $a,a'$. A common neighbour $l$
of $a,b$ would close the three-edge walk $a,b',a',b$ into a walk
of length five. These four positions contribute $2(D+P)$. Inserting
$k-2$ trips along a top edge and back forces $d_l\le y-k(D+P)=L$.
Thus $l=Z$ and $U\cap V=\varnothing$. Since every top endpoint
has a partner on the other side, $R\subseteq U$ and $S\subseteq V$.
Every vertex of $U$ has degree at most $P$ by the edge-sum bound.

Finally, for an edge $uv$ in $U$, choose $a,a'\in S$ adjacent to
$u,v$ respectively and a common neighbour $b\in R$ of $a,a'$.
Close $u,a,b,a',v$ by $vu$ and insert $k-2$ trips along $ab$ and
back. This gives
\[
 d_u+d_v\le y-(k-2)(D+P)-2D-P=P+L.
\]
Interchanging the two sets gives $d_u+d_v\le D+L$ on edges in $V$.
\end{proof}

\section{The vertices missed by the two neighbourhoods}\label{sec:longOdd}

Recall that the top edges join $S$ to $R$. The two neighbourhoods,
with $Z$ removed, are disjoint. We record the bounds of
Proposition~\ref{prop:structure} in the form used below.
\[
 \begin{array}{c|c|c|c}
 \text{set}&\text{top endpoints in the set}
          &\text{degree bound}&\text{internal edge-sum bound}\\ \hline
 U=N(S)\setminus\{Z\}&R&P&P+L\\
 V=N(R)\setminus\{Z\}&S&D&D+L
 \end{array}
\]
Put
\[
 T=S\cup R,\qquad H_0=\{w:w\notin U\cup V\cup\{Z\}\}.
\]
Every member of $H_0$ misses $T$. To place these vertices in the
partition of Section~\ref{sec:cut}, we need two bounds. The first
allows either side of the partition. The second will let us choose a
side on which the vertex has sufficiently small internal degree.

\begin{lemma}\label{lem:coverage}
For all sufficiently late terms and every $w\in H_0$ one has
\[
 d_w<P,\qquad d_w\le |T|.
\]
\end{lemma}

We prove both bounds for every $k\ge2$. We first count positions
on a tight walk and use Lemma~\ref{lem:rows} to obtain $d_w<P$.
For the second bound we use a perturbation at $Z$ that takes
account of the mass of $T$.

\subsection{Counting positions on one walk}

Fix a top edge $ij$ with $i\in S$, $j\in R$. On a tight walk $C$
mark a position $X$ if its vertex sees $i$ and $Y$ if it sees $j$.
Write $a,b$ for the respective numbers of marks and $c$ for the
number of positions in $T$, called \emph{top positions}. Thus
\[
 W_i(C)\le a\le k+1,\qquad W_j(C)\le b,\qquad
 W_w(C)\le r-c\quad(w\in H_0).
\]
The bound on $a$ follows from the proof of Proposition~\ref{prop:structure}.
The last bound holds because $w$ has no neighbour in $T$. A position
with both marks must be $Z$. We first bound $a+b$ in terms of $c$
by replacing arcs of $C$.

\paragraph{Replacing an arc.}
We claim that
\begin{equation}\label{eq:marked-arc}
                  c\ge a+b-2\qquad\text{if }a>0 .
\end{equation}
If $Z$ occurs, Lemma~\ref{lem:variation} gives $k$ top pairs
after deleting $Z$.
Thus $c=r-1$ and only $Z$ can carry both marks, so
the claim follows. Assume that $Z$ is absent and fix an $X$ position.
For each other marked position choose one of the two arcs to it
from the fixed position. Choose the arc of even length if the
other mark is $X$, and of odd length if it is $Y$. The choice is
unique since $r$ is odd. Replace the interior of the chosen arc
by alternating $i,j$, starting with $i$ whenever the interior is
nonempty. For an $X$ end the last interior vertex is $i$, and for a $Y$
end it is $j$ if the interior is nonempty. An arc of length one
is left unchanged. This gives another closed walk of the same
length, since repetitions are allowed.

If there are $2s$ interior positions their new sum is $s(D+P)$.
If there are $2s+1$ it is $D+s(D+P)$. In each case the old sum
was at most the new one, by pairing consecutive positions and
bounding any unpaired degree by $D$. Tightness and feasibility
force equality. Each old pair is therefore a top edge and any
unpaired vertex is a maximum vertex. By Proposition~\ref{prop:structure}
all old interior positions were top positions.

It follows that in each direction from the fixed $X$, only the
first non-top position can be the non-top end of a chosen arc.
Thus at most three marked positions are non-top, including the
fixed one. If~\eqref{eq:marked-arc} fails, the marks are disjoint
and $a+b\ge c+3$, so there must be exactly three marked non-top
positions and every top position must be marked. In particular
the fixed $X$ is non-top and the first non-top position in each
direction is marked. Every intervening position is top and hence
marked, so both immediate neighbours of the fixed position are
marked. Neither can carry $X$, since the even arc to such a neighbour
would have length $2k$ and contain at least one other marked
non-top position in its interior.
Both neighbours therefore carry $Y$, and we may replace the fixed
position by $j$. Tightness and feasibility imply that the old
degree at that position was at least $P$. As the vertex there
sees $i$ of degree $D$, it must itself be a top endpoint,
a contradiction.

\paragraph{The row of the minimum vertex.}
Put $X_0=x_Z$ and $\lambda=z/X_0\in(0,1]$. On every tight walk
we have
\begin{equation}\label{eq:Zcost}
                         W_Z(C)\ge c-k(1-\lambda).
\end{equation}
Indeed, for any top edge $uv$,
$x_Z(W_{Zu}+W_{Zv}-1)\ge x\cdot b^{uv}=z$ since the other
entries of $b^{uv}$ are nonpositive. Charge a top position $l$
the amount $1-W_{Zl}$ and charge other positions zero. Since $S$
and $R$ are independent in the support graph, consecutive top
positions lie on opposite sides and form a top edge. Their total
charge is at most $1-\lambda$. A single top position costs at most
$1-\lambda$, by considering any top edge at its vertex.
The subgraph on $T$ is bipartite, so the odd walk has a non-top
position. Delete it and pair the remaining positions. The total
charge is at most $k(1-\lambda)$ and at least $c-W_Z(C)$.
This proves~\eqref{eq:Zcost}.

\paragraph{The first degree bound.}
By~\eqref{eq:marked-arc} and $a\le k+1\le r-2$ we have
\begin{equation}\label{eq:marks}
                         2a+b\le r+c .
\end{equation}
This also holds for $a=0$ since $b\le r$. For $w\in H_0$ we
deduce that $2W_i(C)+W_j(C)+W_w(C)\le2r$ on every tight walk.
If $d_w\ge P$, the list $i,i,j,w$ would have average degree at
least $(D+P)/2$, contrary to Lemma~\ref{lem:rows}. Hence $d_w<P$.
Since the vertices outside $V$ belong to $U$, $H_0$ or $\{Z\}$,
all of them have degree at most $P$.

\paragraph{A refinement of the mark count.}
If $C$ has a position outside $V$, then
\begin{equation}\label{eq:twomarks}
             c\ge a+b-2\qquad\text{or}\qquad a=0,\ b\le k .
\end{equation}
By~\eqref{eq:marked-arc} it suffices to consider $a=0$, $b>k$.
Since $Z$ would carry both marks, it is absent and each $Y$
lies in $V$. Delete a position outside $V$. Its degree is at most
$P$ by the first bound and the definition of $U$, and no $Y$ mark
has been deleted. Pair the remaining positions consecutively.
As $b>k$, at least one pair has two $Y$ marks, so its degree sum
is at most $D+L$ by
Proposition~\ref{prop:structure}. Thus the whole sum is at most
\[
                    P+(D+L)+(k-1)(D+P)=y .
\]
Equality forces the other $k-1$ pairs to be top edges. Each has
only one end in $V$, so $b\le2+(k-1)=k+1$ and $c\ge2k-2\ge b-2$.

\subsection{Balancing the change at the minimum vertex}
Suppose, along a subsequence, that $w\in H_0$ satisfies $d_w>t$,
where $t=|T|$. Write
\[
 H=1-L-t,\qquad \delta=r/2-y,\qquad L=1/2-\delta-kz .
\]
The identity for $L$ follows from~\eqref{eq:topid}.
We have $H>1-L-P\ge\delta+(k-1/2)z>0$ since $t<d_w<P\le(1+z)/2$.
To bring $t$ into the variation, we move the row of $Z$ towards
the indicator of the complement of $T$. The desired contribution
to the degree derivative is $\mathbf1-W_Z-\mathbf1_T$. Its mean
is $H$, and its sum on a walk is $r-W_Z(C)-c$. This brings
both quantities estimated in~\eqref{eq:marked-arc}
and~\eqref{eq:Zcost} into the same expression.

For a vector $\xi$ of sum zero and a number $A\ge0$, prescribe
\begin{equation}\label{eq:trial}
 f=W\xi+A b^{ij}+\mathbf1-W_Z-\mathbf1_T .
\end{equation}
We use only bounded $A$ and $\|\xi\|_1$. Set
$G=\xi\cdot d+(H+Az)/2$. We claim that Lemma~\ref{lem:variation}
gives the following test.
\begin{equation}\label{eq:trialtest}
 Az+2X_0\ge H,\quad f(C)\le0\ \text{on every tight walk}
                 \quad\Longrightarrow\quad G\le O(\epsilon).
\end{equation}
The first condition ensures that the prescribed change is possible
at $Z$. To see this, first transfer $-Ax_l b^{ij}_l$ from each
$l\ne Z$ to $Z$. This realises $A b^{ij}$ off $Z$ and leaves
$Az$ still to be added to $x_Zd_Z$. Next change each edge $Zl$,
$l\ne Z$, at rate
\[
                 x_l(1-W_{Zl}-\mathbf1_T(l))
\]
in the units of Section~\ref{sec:structure}. This decreases an
entry only on $T$, where $W_{Zl}>0$, and increases it only when
$W_{Zl}<1$. These changes realise the last three terms
of~\eqref{eq:trial} off $Z$. They contribute $H-X_0(1-W_{ZZ})$
to $x_Zd_Z$, where the desired contribution of those three terms
is $X_0(1-W_{ZZ})$. Thus the remaining rate needed at $Z$ alone is
\[
                     Az+2X_0(1-W_{ZZ})-H .
\]
A nonnegative rate is always possible by the second operation of
Section~\ref{sec:structure}. If the rate is negative then $W_{ZZ}>0$
by the first condition of~\eqref{eq:trialtest}, and we may decrease
the loop. In all cases the resulting matrix direction has
$h=A b^{ij}+\mathbf1-W_Z-\mathbf1_T$, hence
$\|h\|_\infty\le A+1$. We have realised $f$ with $\dot m/2=G$.
If $f(C)\le0$ on all tight walks, then~\eqref{eq:direction} gives
$G\le\epsilon K(\|\xi\|_1+A+1)/2$, proving~\eqref{eq:trialtest}.

\paragraph{An adjustment that does not increase any tight walk.}
For bounded $\theta\ge0$ and $0\le\rho\le2\delta/(k+1-y)$ replace
\begin{equation}\label{eq:adjust}
 \xi\ \longleftarrow\
 \xi+\theta\big(2x-\mathbf e_i-\mathbf e_j+\rho(\mathbf e_i-x)\big),
 \qquad A\ \longleftarrow\ A+\theta .
\end{equation}
The vector added to $\xi$ has sum zero. The increase in $A$
helps the first condition of~\eqref{eq:trialtest}. We apply that
test only to the final pair, so the unadjusted pair need not
satisfy the first condition.
The change in $f$ is $\theta(2d-\mathbf1+\rho(W_i-d))$.
Hence the change in $f(C)$ on a tight walk is
\[
 \theta\big(-2\delta+\rho(W_i(C)-y)\big)\le0 ,
\]
since $W_i(C)\le k+1$. Writing $G'$ for the adjusted value, we have
\begin{equation}\label{eq:change-G}
 G'-G=\theta\big(2m-1-z/2+\rho(D-m)\big)
 \ge \theta\big(\rho(D-1/2)-z/2\big)-o(1).
\end{equation}
The inequality uses $m\ge1/2-o(1)$ and $\rho<1$.

\subsection{The two choices of the transfer vector}

\noindent\textit{Completion of the proof of Lemma~\ref{lem:coverage}.}
Passing to a further subsequence, we may assume that one of the
following two cases holds throughout. In each case the adjusted
pair will satisfy both hypotheses of~\eqref{eq:trialtest} with
$G'$ bounded away from zero. All coefficients in the adjustments
are bounded since $z=\Omega(1)$.

\paragraph{No tight walk lies entirely in $V$.}
Put
\[
 g=\min\{1/2,X_0/H\},\qquad
 \xi=g(\mathbf e_w+\mathbf e_Z-\mathbf e_i-\mathbf e_j),\qquad A=2+g .
\]
The two bounds on $g$ have different purposes. The bound $g\le1/2$
will keep the coefficient of $H$ in $G$ nonnegative, and $gH\le X_0$
will allow us to realise the variation at $Z$. Expanding
\eqref{eq:trial} gives
\[
 f=2(W_i+W_j)+gW_w-(1-g)W_Z-(1+g)\mathbf1-\mathbf1_T .
\]
Using $W_w(C)\le r-c$ gives
\[
 f(C)\le 2(a+b)-r-(1+g)c-(1-g)W_Z(C).
\]
If $a=0$ and $b\le k$, this is at most $-1$. In all other cases
\eqref{eq:twomarks} gives $a+b\le c+2$, since every tight walk
has a position outside $V$. Together with~\eqref{eq:Zcost} this yields
\[
 f(C)\le 4-r+(1-g)k(1-\lambda).
\]
Meanwhile, substituting $D+P=1+z$ and $L=1-H-t$, we get
\[
 G=g(d_w-t)+(1-g/2)z+(1/2-g)H .
\]
Choose $\rho=0$ and $\theta=(1-2g)H/z$ in~\eqref{eq:adjust}.
Then $\theta z=(H-2X_0)_+$, so the first condition
of~\eqref{eq:trialtest} holds after adjustment. The cost
$\theta z/2$ in~\eqref{eq:change-G} equals $(1/2-g)H$.
Thus $G'\ge3z/4-o(1)$.

For $k\ge3$, we already have $4-r+k=3-k\le0$.
It remains to check that the adjustment gives enough decrease
when $k=2$. Put $v=1-2g$. The derivative of the weight of any
tight walk after the adjustment is at most
\[
            v-2(1-g)\lambda-2\delta\theta
                 \le v-\lambda-2\delta\theta .
\]
This estimate covers the earlier alternative $a=0$, $b\le k$
as well. In that alternative $f(C)\le-1$ before adjustment,
and $v-2(1-g)\lambda\ge v-2(1-g)=-1$.

The bound is nonpositive if $v=0$. Otherwise $g=X_0/H$, so
$\lambda\theta=v/g$. The arithmetic--geometric mean inequality gives
\[
 \lambda+2\delta\theta\ge 2\sqrt{2\delta v/g}\ge v .
\]
For the last inequality it suffices that $gv\le8\delta$.
Indeed $gv=g(1-2g)\le1/8$ and
$\delta=11/2-\sqrt{30}=1/(22+4\sqrt{30})>1/44$.
Thus the adjusted pair satisfies both hypotheses
of~\eqref{eq:trialtest}, contradicting $G'\ge3z/4-o(1)$.

\paragraph{Some tight walk lies entirely in $V$.}
Every edge of this walk has degree sum at most $D+L$. Summing
over the walk gives $2y\le r(D+L)$, so $D+L\ge1-2\delta/r$.
Since $L=1/2-\delta-kz$ and $t<P=1+z-D$, we obtain
\begin{align}
 D-\tfrac12&\ge(1-2/r)\delta+kz\ge 3\delta/5+2z,\notag\\
 H&>1-L-P\ge 2(1-1/r)\delta+(2k-1)z\ge8\delta/5+3z .
 \label{eq:large-D}
\end{align}
The first bound will quantify the gain from moving some mass
towards the maximum vertex $i$ in~\eqref{eq:adjust}.

Take $\xi=\mathbf e_Z-\mathbf e_j$ and $A=2$. The row $W_Z$
cancels in~\eqref{eq:trial}, so~\eqref{eq:marks} gives
\[
 f(C)\le 2a+b-r-c\le0,\qquad
 G=D+L-1+H/2\ge H/2-2\delta/r .
\]
Choose the adjustment in~\eqref{eq:adjust} with
\[
 \theta=H/z,\qquad
 \rho=\frac{2\delta}{k+1-y}=\frac{4\delta}{1+2\delta}
      =\frac{1}{r+1+\sqrt{r(r+1)}}>\frac{1}{2r+2}.
\]
Here we rationalised $\delta=r+1/2-\sqrt{r(r+1)}$.
The choice $\theta z=H$ guarantees $(2+\theta)z+2X_0\ge H$
and cancels the term $H/2$ against the cost $\theta z/2$
in~\eqref{eq:change-G}. Since the adjustment cannot increase the
weight derivative of any tight walk, it remains to bound
\[
 G'\ge \rho\,\frac{H(D-1/2)}{z}-\frac{2\delta}{r}-o(1).
\]
Keeping just the two cross terms in the product
in~\eqref{eq:large-D} gives
\[
 H(D-1/2)>(8\delta/5)(2z)+(3z)(3\delta/5)=5\delta z.
\]
It follows that
\[
 G'\ge\delta\left(\frac{5}{2r+2}-\frac2r\right)-o(1).
\]
The expression in parentheses is positive for $r\ge5$. This again
contradicts~\eqref{eq:trialtest}, completing the proof of
Lemma~\ref{lem:coverage}.\hfill\qedsymbol

\begin{remark}\label{rem:coverage}
For $r\ge9$ we have $H_0=\varnothing$ for all sufficiently late
terms, so $U$ and $V$ partition the vertices other than $Z$.
Indeed, suppose $k\ge4$ and $w\in H_0$. With $ij$ as above, take
\[
 \xi=\mathbf e_w-\mathbf e_Z+\mathbf e_i-\mathbf e_j,\qquad
 h=3b^{ij}
\]
in Lemma~\ref{lem:variation}. Scaling the transfer used before
Lemma~\ref{lem:rows} by three realises $h$. For any tight walk $C$,
\begin{align*}
 (W\xi+h)(C)
 &=W_w(C)-W_Z(C)+4W_i(C)+2W_j(C)-3r\\
 &\le 4a+2b-2r-c-W_Z(C).
\end{align*}
This is nonpositive if $a=0$. If $a>0$, use
\eqref{eq:marked-arc}, \eqref{eq:Zcost} and $a\le k+1$ to bound
the right side by
\[
 2a+4-2r+k(1-\lambda)\le4-k-k\lambda<0 .
\]
Yet $\xi\cdot d=d_w-L+D-P\ge0$ and $x\cdot h=3z$.
As $\|\xi\|_1\le4$ and $\|h\|_\infty\le3$, inequality~\eqref{eq:direction}
gives $3z\le7K\epsilon$, contradicting $z=\Omega(1)$.
\end{remark}

\section{A partition and a signed edge count}\label{sec:cut}

We keep the notation of Proposition~\ref{prop:structure} and
Lemma~\ref{lem:coverage}. We will put $V$ on one side of a partition
and $U$ on the other. Edges internal to $U$ and $V$ already satisfy
degree bounds. The two issues are to place the remaining vertices
and to account for internal edges incident with them. We use a
signed edge count adapted from~\cite{Davis}.

We may split a vertex into copies of arbitrary positive masses
summing to its original mass. The copies have the original row of
$W$, with every entry between copies of the same vertex given by
the old diagonal entry. This operation preserves all degrees.
We use splitting only for counting. All integrals below are
finite sums with respect to the masses, and double
integrals use the product masses. In particular
\[
 d_E(i)=\int_E W_{ij}\,dx_j=\sum_{j\in E}x_jW_{ij}.
\]
Recall that $z=D+P-1>0$.

\begin{lemma}\label{lem:cut}
After splitting vertices there is a partition into $A,B$ with
$|A|=P$, $d_i\le P$ on $B$ and at least $z$ mass of degree $L$
on $A$. Let $\psi_A,\psi_B:[-1,1]\to[-1,1]$ be any odd
nondecreasing functions taking the value $1$ at $1$, and set
\[
 \sigma_i=
 \begin{cases}
 \psi_A(2(D-d_i)/(D-L)-1),&i\in A,\\
 \psi_B(2(P-d_i)/(P-L)-1),&i\in B .
 \end{cases}
\]
Then
\begin{equation}\label{eq:cut-sign}
 \int_A(D-d_i-z)\sigma_i+\int_B(P-d_i)\sigma_i
 \le\int_{A\times B}(\sigma_i+\sigma_j)_+ .
\end{equation}
\end{lemma}

\begin{proof}
There are two requirements on the partition. Its part sizes
must convert degree deficits into differences between missing
cross edges and internal edges. Also, if an internal edge gives
a negative sum of test values, we need to account for it using
missing cross edges. We arrange the second property first, leaving
the mass at $Z$ free to adjust the part sizes.

\paragraph{Placing the vertices outside the two neighbourhoods.}
First place $V$ on the first side and $U$ on the second, so
$S$ is on the first and $R$ on the second. Leave $Z$ aside.
Distribute $H_0$ between the sides, allowing splits, and call
the resulting sides $A',B'$. A vertex of $H_0$ placed in $A'$
misses every member of $R$ on the other side. We want its
internal degree to be at most $|R|$.
The analogous bound for a vertex placed in $B'$ is $|S|$.
To obtain both bounds at once, minimise
\[
 \frac12\int_{A'\times A'} W_{ij}
 +\frac12\int_{B'\times B'} W_{ij}
 -|R|\,|A'\setminus V|-|S|\,|B'\setminus U|.
\]
For each $w\in H_0$ the variable is the mass $p_w\in[0,x_w]$
placed in $A'$, with $x_w-p_w$ placed in $B'$. Each integral
counts copies with their assigned masses. The objective is a
polynomial on a product of closed intervals and hence attains
a minimum. By symmetry of $W$, its derivative with respect
to $p_w$ at this minimum is
\[
 (d_{A'}(w)-|R|)-(d_{B'}(w)-|S|).
\]
Indeed the factor $1/2$ cancels the two appearances of a variable
in an integral. For a loop at $w$ the two internal terms are
$W_{ww}(p_w^2+(x_w-p_w)^2)/2$, whose derivative is
$W_{ww}(p_w-(x_w-p_w))$, as included in the displayed difference.

By Lemma~\ref{lem:coverage},
\[
 d_{A'}(w)+d_{B'}(w)=d_w-x_ZW_{wZ}\le |S|+|R|.
\]
Thus the two parenthesised quantities sum to at most zero.
If $p_w>0$, decreasing $p_w$ is feasible. The derivative is
therefore nonpositive, so the first quantity is at most the
second and hence at most zero. This proves $d_{A'}(w)\le |R|$.
If $p_w<x_w$, increasing $p_w$ is feasible, and the same argument
gives $d_{B'}(w)\le |S|$. If $0<p_w<x_w$, both inequalities
hold. Thus each copy of positive mass satisfies the bound for
its own side.

\paragraph{Splitting the minimum vertex.}
We have $|B'|\ge |U|\ge D-x_Z$ and $|A'|\ge |V|\ge P-x_Z$ by
taking the rows of a member of $S$ and a member of $R$.
For example, a vertex in $S$ has degree $D$ and all its neighbours
lie in $U\cup\{Z\}$, of mass $|U|+x_Z$.
Since $|A'|+|B'|=1-x_Z$, we obtain
\[
 P-x_Z\le|A'|\le1-D=P-z,\qquad z\le P-|A'|\le x_Z .
\]
Put mass $P-|A'|$ of $Z$ into $A'$ and the remaining mass into
$B'$, obtaining $A,B$. Lemma~\ref{lem:coverage} gives the
required upper bound on $d_i$ for the copies from $H_0$ in $B$.
The other vertices in $B$ come from $U$ or $Z$ and also have
degree at most $P$. The partition is now fixed, independently
of the test functions.

\paragraph{Counting the internal edges.}
Put $s_{ij}=\sigma_i+\sigma_j$. For $i\in A$ we have
\[
 D-d_i-z=|B|-d_B(i)-d_A(i).
\]
For $j\in B$ the analogous identity is
$P-d_j=|A|-d_A(j)-d_B(j)$. Multiply each identity by the
corresponding test value and sum. By symmetry the left side
of~\eqref{eq:cut-sign} equals
\[
 \int_{A\times B}(1-W_{ij})s_{ij}
 -\frac12\int_{A\times A}W_{ij}s_{ij}
 -\frac12\int_{B\times B}W_{ij}s_{ij}.
\]
The factors $1/2$ account for the two orientations of each
internal pair, with the same identity valid on the diagonal.
Subtracting the first integral from the right side of
\eqref{eq:cut-sign} gives
\[
 \int_{A\times B}\big(W_{ij}(s_{ij})_+
        +(1-W_{ij})(-s_{ij})_+\big).
\]
This is nonnegative. We show it covers every negative contribution
of $s_{ij}$ from internal edges.

For an edge $ij$ within $V$ the sum of the arguments of
$\psi_A$ is $2(D+L-d_i-d_j)/(D-L)\ge0$ by
Proposition~\ref{prop:structure}. If $p+q\ge0$, oddness and
monotonicity give $\psi_A(p)\ge\psi_A(-q)=-\psi_A(q)$.
Thus $s_{ij}\ge0$. The same holds within $U$
using $\psi_B$, and for every edge touching a copy of $Z$, whose value is
$+1$. All remaining internal edges touch $H_0$. For an endpoint
$w$ there, $(-s_{wj})_+\le1-\sigma_w$. Thus the total negative part of
the two internal integrals, with factors $1/2$, is at most
\[
 \int_{A'\setminus V}(1-\sigma_w)d_{A'}(w)
 +\int_{B'\setminus U}(1-\sigma_w)d_{B'}(w).
\]
Indeed, for a pair with just one end in $H_0$, the two
orientations and the factor $1/2$ give exactly one charge to that
end. For a pair with both ends in $H_0$ we allow a charge at each
end. This is an upper bound also for a loop, where the right side
uses the entire diagonal term and the internal integral uses half.

By the choice of $A',B'$ the bound on the negative part is at most
\[
 |R|\int_{A'\setminus V}(1-\sigma_w)
 +|S|\int_{B'\setminus U}(1-\sigma_w).
\]
These are precisely the contributions to the cross-term difference
from the two disjoint rectangles $(A'\setminus V)\times R$ and
$S\times(B'\setminus U)$. Every entry there is zero, and all
members of $S\cup R$ have sign $-1$. For example, a pair $(w,j)$
in the first rectangle contributes $(-s_{wj})_+=1-\sigma_w$.
This proves~\eqref{eq:cut-sign}.
\end{proof}

\section{The two parts and their degree distributions}\label{sec:scalarOdd}

We combine the degree bounds and signed inequality of
Lemma~\ref{lem:cut} with~\eqref{eq:topid}. The test function on
each side assigns negative values to degrees near the upper bound
and positive values to degrees near $L$. Choosing its slope separately
on the two sides lets us control the cross terms in~\eqref{eq:cut-sign}
by the same integrals that occur on the left.

We state the remaining assertion without reference to the graph.
All scalar variables introduced in this section are local to it.

\begin{proposition}\label{prop:scalarOdd}
Let $r=2k+1\ge5$ be odd. Suppose $1\ge D\ge P>L\ge0$ satisfy
\[
 k(D+P)+L=\sqrt{r(r+1)}-(k+1),\qquad z=D+P-1>0 .
\]
Let $A,B$ partition a finite probability space, with $|A|=P$.
Suppose the function $d$ takes values in $[L,D]$ on $A$ and in $[L,P]$
on $B$, and that $|\{i\in A:d_i=L\}|\ge z$. Write
\[
 e_i=D-d_i\quad(i\in A),\qquad f_j=P-d_j\quad(j\in B),
 \qquad u=(D-L)/2,\qquad g=(P-L)/2.
\]
Suppose that for all odd nondecreasing functions
$\psi_A,\psi_B:[-1,1]\to[-1,1]$ with $\psi_A(1)=\psi_B(1)=1$,
the values $\sigma_i=\psi_A(e_i/u-1)$ on $A$ and
$\sigma_j=\psi_B(f_j/g-1)$ on $B$ satisfy
\begin{equation}\label{eq:scsign}
 \int_A(e_i-z)\sigma_i+\int_B f_j\sigma_j
 \le\int_{A\times B}(\sigma_i+\sigma_j)_+ .
\end{equation}
For any sequence of such data with $z$ and $P-L$ bounded away
from zero, we have $\limsup\int d<1/2$.
\end{proposition}

\subsection{A deterministic choice of test function}

For $0<t\le1$ define $\psi_t(q)=\max\{-1,\min\{q/t,1\}\}$, and put
$\psi_0(q)=\operatorname{sgn}(q)$, with $\psi_0(0)=0$. These functions
are odd and nondecreasing, with $\psi_t(1)=1$. The threshold functions in the two-neighbourhood argument
of~\cite{Davis} give a useful interpretation. For $t>0$ we have
\[
 \psi_t(q)=\frac1t\int_0^t
       \operatorname{sgn}(q)\,\mathbf1_{\{|q|>a\}}\,da .
\]
Thus $\psi_t$ averages the sign over a uniform choice of threshold
in $[0,t]$. We select a single value of $t$ on each part.
The next lemma gives a quadratic bound for this choice. Its two
coefficients allow the estimates on the two parts to be combined
by Cauchy--Schwarz.

\begin{lemma}\label{lem:clip}
Let $q$ take values in $[-1,1]$ on a finite set with nonnegative
masses, which need not sum to one. For $\psi=\psi_t(q)$ put
\[
 s=\int\frac{1+q}2,\quad X=\int\frac{1+\psi}2,\quad
 N=\int\frac{1-|\psi|}2,\quad R=\int\frac{(1+q)(1+\psi)}2 .
\]
There is a $t\in[0,1]$ for which $X\le s$ and
\begin{equation}\label{eq:clip}
 s(R-X/3)\ge \tfrac32(X-N)^2+\tfrac16(X+N)^2 .
\end{equation}
\end{lemma}

\begin{proof}
If $q\le0$ almost everywhere, take $t=0$. Then $X=N=R$ is half
the mass at $q=0$, so $X\le s$ and~\eqref{eq:clip} reduces to
$2sX/3\ge2X^2/3$.

Suppose now that $q>0$ on a set of positive mass. The assertions
are homogeneous in the masses, so we may normalise them by
$\int(1+q)=1$. Write
\[
 x=\int(1+\psi)>0,\qquad i=\frac{\int(1-|\psi|)}x,\qquad
 B=\int q(1+\psi).
\]
Since $x(1-i)=2\int\psi_+>0$, we have $0\le i<1$.
Now $2s=1$, $2X=x$, $2N=ix$ and $2R=x+B$.
Substituting these identities, we need $x\le1$ and
\[
 B+\tfrac23 x\ge x^2 F(i),\qquad
 F(i)=\tfrac32(1-i)^2+\tfrac16(1+i)^2 .
\]
Write $p=2/3$. We first bound $B$ for an arbitrary choice of
$t$. We shall then choose $t$ so that the error in this bound
is at most $px(1-x)$.

\paragraph{A bound valid for every slope.}
For $0<t<1$, the function $1+q-t(1+\psi)$ is nonnegative and equals
$1-t$ on $E=\{|q|<t\}$. Hence $(1-t)|E|\le1-tx$. Since $1-|\psi|$
vanishes off $E$, Cauchy--Schwarz gives
\[
 (ix)^2\le |E|\int(1-|\psi|)^2,\qquad
 \int(1-|\psi|)^2\ge\frac{i^2x^2(1-t)}{1-tx}.
\]
The denominator is positive, since $1+q-t(1+\psi)\ge1-t$ on
the set where $q>0$. Moreover $q(1+\psi)\ge t\psi(1+\psi)$
pointwise, by inspection of the three intervals of the definition
of $\psi_t$. Consequently
\begin{align}
 \frac Bt&\ge\int\psi(1+\psi)
 =x-2ix+\int(1-|\psi|)^2 \notag\\
 &\ge x\left((1-i)^2-\frac{i^2(1-x)}{1-tx}\right).
 \label{eq:clip-CS}
\end{align}
To get the last line, substitute the bound on $\int(1-|\psi|)^2$
and use $1-2i+i^2x(1-t)/(1-tx)=(1-i)^2-i^2(1-x)/(1-tx)$.

\paragraph{Choosing the slope once.}
Put $a(i)=1-2i/3$. We use the two elementary inequalities
\begin{equation}\label{eq:clip-F}
 F(i)\le p+a(i)(1-i)^2,\qquad a(i)i^2\le p(1-a(i)).
\end{equation}
For the first inequality in~\eqref{eq:clip-F}, subtract $F(i)$
from the right side to obtain
$2i^2(1-i)/3$. For the second, use
$i(1-2i/3)\le3/8\le4/9$ and multiply by $i$.

Take the \emph{first} $t\in[0,1]$ at which
\[
                      x(t)\le1\qquad\text{and}\qquad t\ge a(i(t)).
\]
Such a first point exists. The functions $x,i,B$ are continuous
even at zero, since the set of atoms is finite and $\psi_t(0)=0$.
Both conditions hold at $1$, where $x(1)=1$, and the second fails
at $0$. Hence our choice has $t>0$.

To see why this choice works, consider any $0<\tau<t$, evaluating
$x,i,B$ at $\tau$. We claim that
\[
                  B\ge \tau x(1-i)^2-px(1-x)_+ .
\]
If $x>1$, then $1-x<0$ and $1-\tau x>0$. In this case
\eqref{eq:clip-CS} gives $B\ge\tau x(1-i)^2$ directly. If $x\le1$, the choice of $t$
implies $\tau<a(i)$. Thus
\[
 \tau i^2\le a(i)i^2\le p(1-a(i))\le p(1-\tau x),
\]
which gives the claim by~\eqref{eq:clip-CS} with parameter $\tau$.

Pass to the limit as $\tau\uparrow t$ in the claim. In this way
we never divide by $1-tx$ at the possible endpoint $t=x=1$.
At the chosen point we have $x\le1$ and $t\ge a(i)$, so
\[
 B+px\ge tx(1-i)^2+px^2
       \ge x^2\big(p+a(i)(1-i)^2\big)\ge x^2F(i).
\]
This proves~\eqref{eq:clip}.
\end{proof}

\subsection{Combining the two parts}

\noindent\textit{Proof of Proposition~\ref{prop:scalarOdd}.}
Suppose there is a sequence as in the proposition with $\int d$
tending to a value at least $1/2$. Put $t=1/2-P$.
We separate a mass $z$ of degree $L$ in $A$, splitting an atom
if needed. Its test value is fixed at $1$ for every choice of
slope, which will give a linear term in the estimate below.
Apply Lemma~\ref{lem:clip} on the rest of $A$ with $q=e/u-1$ and on
$B$ with $q=f/g-1$. Write $s,w$ for the respective integrals of
$(1+q)/2$ and use subscripts $A,B$ for $X,N,R$. Use the two functions
so obtained for $\psi_A,\psi_B$ in~\eqref{eq:scsign}.
The full deficit integrals are $\int_A e=2u(z+s)$ and
$\int_B f=2gw$. Using $D=1+z-P$ gives
\begin{align*}
 \int d&=PD+(1-P)P-2u(z+s)-2gw\\
       &=1/2-2t^2+Pz-2u(z+s)-2gw.
\end{align*}
Since $\int d\ge1/2-o(1)$, we obtain
\begin{equation}\label{eq:scbudget}
                  us+gw\le Pz/2-t^2-uz+o(1).
\end{equation}

For $a,b\in[-1,1]$ we have
\[
 2(a+b)_+\le(1+a)(1+b)-(1-|a|)(1-|b|).
\]
There is equality for like signs, and for $a\ge0\ge b$ this is
$(a+b)_+\le a(1+b)$. Thus the right side of~\eqref{eq:scsign}
is at most $2zX_B+2C$, where $C=X_AX_B-N_AN_B$.
On the left, $\int_A\sigma_i=2(z+X_A)-P$ and
\[
 \int_A e_i\sigma_i=2u(z+R_A-s),\qquad
 \int_B f_j\sigma_j=2g(R_B-w).
\]
For example, on the part of $A$ left after removing mass $z$,
we have $e=u(1+q)$, so its contribution is $2u(R_A-s)$.
Substituting the three identities in~\eqref{eq:scsign}, dividing
by two and collecting terms gives
\[
 uz-z^2+Pz/2-(us+gw)
 \le z(X_A+X_B)-(uR_A+gR_B-C).
\]
Apply~\eqref{eq:scbudget} to the left side and pass to a subsequence
on which all the bounded scalar parameters converge. Keeping the
same symbols for their limits, we obtain
\begin{equation}\label{eq:scsecond}
 z(2u-z)+t^2\le z(X_A+X_B)-\mathcal D,\qquad
 \mathcal D=uR_A+gR_B-C .
\end{equation}
By hypothesis $z,g>0$ in the limit. All inequalities from
Lemma~\ref{lem:clip} persist, as does~\eqref{eq:scbudget} with
the $o(1)$ term removed. No convergence of the underlying
probability spaces or test functions is required.

Write $Y_A=R_A-X_A/3$ and $Y_B=R_B-X_B/3$. We record why these
numbers are nonnegative even if a limiting deficit vanishes.
Before passage to the limit we have
\[
 0\le N_A\le X_A\le s,\qquad 0\le R_A\le2s,
 \qquad 0\le N_B\le X_B\le w,\qquad 0\le R_B\le2w.
\]
Indeed $1-|\psi|\le1+\psi\le2$, and the bounds for $X_A,X_B$
come from Lemma~\ref{lem:clip}. These scalar inequalities persist
in the limit. Thus if $s=0$ then $X_A=R_A=0$ and $Y_A=0$. If
$s>0$, the limiting inequality~\eqref{eq:clip} gives $Y_A\ge0$.
The same argument gives $Y_B\ge0$.

We will show in Section~\ref{sec:scalarstep} that $sw\le4ug$.
Under this condition we claim that
\begin{equation}\label{eq:two-bounds}
            C\le uY_A+gY_B,\qquad
            sY_A\ge\tfrac35 X_A^2,\qquad wY_B\ge\tfrac35 X_B^2.
\end{equation}
The same quadratic form in~\eqref{eq:clip} yields all three
estimates. For the first, write $a_\pm=X_A\pm N_A$ and
$b_\pm=X_B\pm N_B$. Cauchy--Schwarz gives
\begin{align*}
 C^2&=\tfrac14(a_-b_++a_+b_-)^2\\
 &\le(\tfrac32a_-^2+\tfrac16a_+^2)(\tfrac16b_+^2+\tfrac32b_-^2)
 \le swY_AY_B.
\end{align*}
Hence $C\le2\sqrt{ugY_AY_B}\le uY_A+gY_B$.
For the other two inequalities, complete a square in~\eqref{eq:clip}
on each part separately, using
\[
 \tfrac32(X-N)^2+\tfrac16(X+N)^2
             =\tfrac35 X^2+\tfrac53(N-\tfrac45 X)^2 .
\]
We shall use the first estimate to control the sum of two
normalised quantities and the last two to control their difference.

\subsection{The final estimate}\label{sec:scalarstep}

\paragraph{A square identity.}
We first verify $sw\le4ug$. In fact the upper bound in
\eqref{eq:scbudget} differs from $4ug$ by a square. Put
\[
 \delta=r+\tfrac12-\sqrt{r(r+1)},\quad
 H=\frac{r+\sqrt{r(r+1)}}2,\quad h=\frac{D-P}{2z},\quad
 Q=\frac{\delta}{2z}+\frac r4 .
\]
Then $L=1/2-\delta-kz$, $t=z(h-1/2)$ and
$U=u/z=Q+h/2$, $G=g/z=Q-h/2$. Directly,
\begin{align*}
 \frac{4ug-(Pz/2-t^2-uz)}{z^2}
 &=4UG-\frac{P}{2z}+(h-1/2)^2+U\\
 &=4Q^2+Q-\frac1{4z}=(2Q-H)^2.
\end{align*}
For the last equality, rationalise $\delta$ to get
$1/(2\delta)=1+4H$ and note that $4H^2=r(1+4H)$. Thus
$1/(4z)=(1+4H)(Q-r/4)=(1+4H)Q-H^2$.
Putting $i=s/g$, $j=w/u$ and $\lambda=H/Q$, we obtain
from~\eqref{eq:scbudget} and $0<UG\le Q^2$
\begin{equation}\label{eq:scupper}
 i+j\le4-\frac{(2Q-H)^2}{UG}\le
 4-(2-\lambda)^2=\lambda(4-\lambda)\le4 .
\end{equation}
In particular $0<\lambda\le4$. By the arithmetic--geometric
mean inequality applied to three copies of $\lambda/3$ and one
of $4-\lambda$, we have
$(i+j)/Q^2\le\lambda^3(4-\lambda)/H^2\le27/H^2<1$
since $H\ge26/5$.

Also $sw=ug\,ij\le ug(i+j)^2/4\le4ug$ by~\eqref{eq:scupper}.
Thus the estimates in~\eqref{eq:two-bounds} apply.

\paragraph{Controlling the difference between the two sides.}
Put
\[
 x_A=X_A/g,\qquad x_B=X_B/u,\qquad \ell=x_A+x_B,\qquad \Delta=|x_A-x_B|.
\]
Since $X_A\le s$ and $X_B\le w$ by Lemma~\ref{lem:clip},
we have $\ell\le i+j\le\min\{4,Q^2\}$.
Dividing~\eqref{eq:scsecond} by $z^2$ gives
\[
 2Q+h^2-\tfrac34\le Gx_A+Ux_B-UG\,\frac{\mathcal D}{ug}.
\]
Here we used $2U-1+(h-1/2)^2=2Q+h^2-3/4$ on the left.
On the right, the coefficients of $x_A$ and $x_B$ are different.
Indeed,
\[
              Gx_A+Ux_B=Q\ell+\tfrac12h(x_B-x_A).
\]
We need an estimate that controls this difference. To obtain one,
we work with the part of $\mathcal D$ left after subtracting
$(uX_A+gX_B)/3$. Put
\[
 M=\frac{Y_A}{g}+\frac{Y_B}{u},\qquad
 \frac{\mathcal D}{ug}=\frac{\ell}{3}+M-\frac{C}{ug}.
\]
By the first estimate in~\eqref{eq:two-bounds} we have
$M-C/(ug)\ge0$. The other two estimates give
\[
 x_A\le\sqrt{\frac53\,i\,\frac{Y_A}{g}},\qquad
 x_B\le\sqrt{\frac53\,j\,\frac{Y_B}{u}} .
\]
Adding and applying Cauchy--Schwarz, we find that
$\ell^2\le\tfrac53(i+j)M\le\tfrac{20}3 M$. This argument also
covers $i=0$ or $j=0$. Since $C\le X_AX_B$, we conclude that
\[
 M-\frac{C}{ug}\ge \frac{3\ell^2}{20}-x_Ax_B
                   =\frac{\Delta^2}{4}-\frac{\ell^2}{10}.
\]

The mixed term in $Gx_A+Ux_B$ is at most $h\Delta/2$. To control it,
we take a weighted average of the two lower bounds for $M-C/(ug)$.
Give the last bound weight $4/(9Q^2)$ and the bound zero the
remaining weight. Both weights are nonnegative since $Q\ge H/4>1$.
With this choice, multiplying by $Q^2$ will give a term $\Delta^2/9$.
Using $\ell\le Q^2$ gives
\begin{align*}
 \frac{\mathcal D}{ug}
 &\ge \frac{\ell}{3}+
 \frac{4}{9Q^2}\left(\frac{\Delta^2}{4}-\frac{\ell^2}{10}\right)\\
 &\ge K,\qquad
 K=c\ell+\frac{\Delta^2}{9Q^2},\qquad c=\frac{13}{45}.
\end{align*}
As $\Delta\le\ell\le Q^2$ and $\ell\le4$, we have
$K\le(c+1/9)\ell\le8/5$. Recall that $UG=Q^2-h^2/4>0$.
Substituting in the inequality obtained from~\eqref{eq:scsecond},
we get
\begin{align*}
 2Q+h^2-\tfrac34
 &\le Q\ell+h\Delta/2-(Q^2-h^2/4)K\\
 &\le \ell(Q-cQ^2)+h\Delta/2-\Delta^2/9+2h^2/5\\
 &\le \ell(Q-cQ^2)+h^2 .
\end{align*}
In the last step we used
$h\Delta/2-\Delta^2/9=9h^2/16-(\Delta/3-3h/4)^2$ and $9/16+2/5<1$.

It follows that $0<2Q-3/4\le\ell(Q-cQ^2)$. In particular
$Q-cQ^2>0$, so we may replace $\ell$ by its upper bound
$\lambda(4-\lambda)$ from~\eqref{eq:scupper}. Divide by $Q$
and use $Q=H/\lambda$. Since $H\ge26/5$, we have
$cH\ge3/2$ and $3/(4H)\le3/20$. Recalling $0<\lambda\le4$, we obtain
\begin{align*}
 0&\ge 2-\frac{3\lambda}{4H}-(4-\lambda)(\lambda-cH)\\
  &\ge 2-\frac{3\lambda}{20}-(4-\lambda)(\lambda-3/2)\\
  &=\left(\lambda-\frac{113}{40}\right)^2+\frac{31}{1600}>0 .
\end{align*}
This contradiction proves
Proposition~\ref{prop:scalarOdd}.\hfill\qedsymbol

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Apply Proposition~\ref{prop:scalarOdd} to the sequence constructed
in Section~\ref{sec:structure}, discarding finitely many initial terms.
Lemma~\ref{lem:cut} supplies all the signed inequalities, and
\eqref{eq:topid} gives the required identity. Both $z$ and $P-L$
stay bounded away from zero. Thus $\limsup m<1/2$, contradicting
\eqref{eq:alternatives}.
\end{proof}

\section{Exceptional orders and extremal graphs}\label{sec:exceptions}

We now apply the two arithmetic tests to count the orders at which
rounding adds one to the minimum and those at which the partition
in Theorem~\ref{thm:rigid} characterises all extremal graphs.

\subsection{Orders with the larger value}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
The formula follows from Theorem~\ref{main} and the evaluation of
$U_n$ in Section~\ref{sec:oddsetup}. By~\eqref{eq:tiny},
$0<f(n,r)-yn\le1+O_r(1/n)$. Define
positive integers $a_j,b_j$ by
\[
 a_j+b_j\sqrt{D_0}=(2r+1+2\sqrt{D_0})^j,\qquad j\ge1.
\]
Since $(2r+1)^2-4D_0=1$, multiplication by the conjugate gives
\[
 a_j^2-D_0b_j^2=1,\qquad
 0<a_j-b_j\sqrt{D_0}=(2r+1+2\sqrt{D_0})^{-j}\to0 .
\]
Also $b_j$ is even by the binomial expansion.
For $n=b_j$ we have $X_n=a_j$. Thus
$X_n^2-4D_0m_n=1-4D_0<0$. By~\eqref{eq:direct} the error
tends to $1$ along this sequence.
For $n=D_0b_j$ we have $X_n=D_0a_j$ for large $j$.
Here $d_n=0$ and $X_n^2-4D_0m_n=D_0^2-4D_0>0$.
The error is then $D_0(a_j-b_j\sqrt{D_0})\to0$.

We next count the orders at which $f(n,r)=t_n+1$. Put
\[
 A=2r+1,\qquad
 \eta=(A+2\sqrt{D_0})^2=1+8D_0+4A\sqrt{D_0}.
\]
For integers $X>0$ and $n\ge0$, let $\xi=X+n\sqrt{D_0}$ and
$H=X^2-D_0n^2$. Write $\epsilon_n=0$ for even $n$ and
$\epsilon_n=1$ for odd $n$. Consider the condition
\begin{equation}\label{eq:orbit-test}
 0<H<D_0(4-\epsilon_n)+\operatorname{dist}(AX,D_0\mathbb Z)^2 .
\end{equation}
Since $4m_n=n^2+4-\epsilon_n$, for $X=X_n$ and all sufficiently
large $n$ this is precisely the second case of~\eqref{eq:direct}.
Let $\mathcal R_r$ be the set of $\xi$ satisfying~\eqref{eq:orbit-test}
and
\[
                         \sqrt H\le\xi<\eta\sqrt H.
\]
It contains $1$. It is finite because $H<4D_0+D_0^2/4$ bounds
$\xi$ in this interval, and hence bounds both nonnegative integer
coordinates.

Multiplication by $\eta$ or $\eta^{-1}=1+8D_0-4A\sqrt{D_0}$
preserves integrality, $H$, the residue of $X$ modulo $D_0$ and
the parity of $n$. Indeed, the new coordinates are
\[
 X'=(1+8D_0)X\pm4AD_0n,\qquad n'=(1+8D_0)n\pm4AX ,
\]
and $\eta$ has norm one. Thus the test is unchanged whenever the
new coordinates have the required signs. Every $\xi$ satisfying~\eqref{eq:orbit-test}
has a unique expression $\xi=\xi_0\eta^j$ with $\xi_0\in\mathcal R_r$
and $j\ge0$. Indeed, the conjugate of $\xi$ is $H/\xi$, so that
$\xi\ge\sqrt H$. Choose the unique $j$ such that
$\xi_0=\xi\eta^{-j}\in[\sqrt H,\eta\sqrt H)$. Since
$0<H/\xi_0\le\xi_0$, the coordinates of $\xi_0$ have the required signs.

Conversely, fix $\xi_0\in\mathcal R_r$ of norm $H$ and write
$\xi_0\eta^j=X_j'+n_j\sqrt{D_0}$ for $j\ge0$. Then
\[
 n_j=\frac{\xi_0\eta^j-H/(\xi_0\eta^j)}{2\sqrt{D_0}},
 \qquad X_j'-n_j\sqrt{D_0}=\frac{H}{\xi_0\eta^j}.
\]
The first expression increases strictly, and the second tends to
zero from above. Hence $X_j'=X_{n_j}$ for all sufficiently large
$j$. Furthermore $n_j/\eta^j\to\xi_0/(2\sqrt{D_0})>0$.
It follows by taking logarithms that the number of indices with
$n_j\le N$ is $(\log N)/\log\eta+O_r(1)$. We may absorb the
finitely many initial exceptions because $\mathcal R_r$ is finite.
For large $n$ the orders so obtained
are distinct, by uniqueness of $X_n$ and of the representation.
This proves the assertion with
\begin{equation}\label{eq:exception-constant}
                     c_r=\frac{|\mathcal R_r|}{\log\eta}.
\end{equation}
\end{proof}

\subsection{Orders near the partition threshold}\label{sec:signs}

We first show why the strict inequality in Theorem~\ref{thm:rigid}
matters even when the rounding error is very close to $\kappa$.
Retain the integers $a_j,b_j$ and the unit $\eta$ from the proof
of Corollary~\ref{cor:sharp}. Take
\[
 h\in\{1,3k+2,D_0\},\qquad n=h b_{2j}-1 .
\]
For all sufficiently large $j$ these orders are odd and satisfy
\[
 X_n=h a_{2j}-r,\qquad
 \tau_n=\kappa+h\eta^{-j}=\kappa+\Theta_r(1/n).
\]
Indeed, $a_{2j}-b_{2j}\sqrt{D_0}=\eta^{-j}$ and
$0<\kappa+h\eta^{-j}<1$. By~\eqref{eq:tiny} and Theorem~\ref{main},
$f(n,r)=t_n$ in all three families. We have
$Q_n=h a_{2j}\equiv h\pmod{D_0}$ and
$Q_n^2-D_0(n+1)^2=h^2$, whence
\[
 E_n=h^2-2D_0-d(h)^2 .
\]
This is negative for $h=1$ and positive for $h=D_0$.
For $h=3k+2$, observe that
\[
 (2r+1)h=3D_0-k,\qquad h^2-k^2=2D_0 .
\]
Thus $d(h)=k$ and $E_n=0$. In particular, both the validity and
the failure of the partition description occur infinitely often
within $O_r(1/n)$ above $\kappa$. No larger constant can replace
$\kappa$ in the first implication of~\eqref{eq:threshold}.

We next count the orders for which the partition describes all
extremal graphs, excluding the orders where condition \textup{(i)}
of Theorem~\ref{thm:rigid} holds for no graph. Define
\[
 \mathcal R_r^0=\{X+j\sqrt{D_0}\in\mathcal R_r:
   j\text{ is even},\ X^2-D_0j^2=2D_0+d(X)^2\},
 \qquad c_r^0=\frac{|\mathcal R_r^0|}{\log\eta}.
\]
We have $0<c_r^0<c_r$ since $3k+2\in\mathcal R_r^0$ by the
identities above, whereas $1\in\mathcal R_r\setminus\mathcal R_r^0$.

\begin{proposition}\label{prop:partition-count}
For every fixed odd $r\ge5$,
\[
 \#\{r\le n\le N:f(n,r)=t_n,\ E_n<0\}
       =\kappa N-c_r^0\log N+O_r(1).
\]
\end{proposition}

\begin{proof}
Write $I_n=\mathbf1_{\{f(n,r)=t_n+1\}}$.
Since $\tau_n\ne\kappa$, we have
\[
 \mathbf1_{\{\tau_n<\kappa\}}=X_{n+1}-X_n-r .
\]
When $\tau_n<\kappa$, we have $E_n<0$ and
$\tau_{n+1}=1+\tau_n-\kappa>1/2$, so $I_{n+1}=0$ for large $n$.
When $\tau_n>\kappa$, we have $Q_n=X_{n+1}$ and
\[
 E_n=X_{n+1}^2-4D_0m_{n+1}-d_{n+1}^2+2D_0\epsilon_n .
\]
By~\eqref{eq:direct}, $I_{n+1}=1$ precisely when $E_n<2D_0\epsilon_n$
for large $n$ in this case. Since $E_n$ is a multiple of $2D_0$
by~\eqref{eq:Jmax}, the two cases give
\[
 \mathbf1_{\{E_n<0\}}
 =X_{n+1}-X_n-r+I_{n+1}
    -\mathbf1_{\{n\text{ odd},\,E_n=0\}} .
\]
Moreover $I_n=1$ implies $E_n<0$ by~\eqref{eq:tiny}
and~\eqref{eq:threshold} for large $n$. Subtracting $I_n$ and summing
leaves $\kappa N+O_r(1)$ minus the number of odd orders with $E_n=0$.

For odd $n$ with $E_n=0$ we have $\tau_n>\kappa$ and, setting $j=n+1$,
\[
 j\text{ is even},\qquad X_j^2-D_0j^2=2D_0+d(X_j)^2 .
\]
Conversely, these conditions give $\tau_j=O_r(1/j)$, so for large $j$
we have $\tau_{j-1}=\kappa+\tau_j$ and $Q_{j-1}=X_j$.
Hence $E_{j-1}=0$. The parity, norm and residue conditions defining
$\mathcal R_r^0$ are preserved under multiplication by $\eta$ and its
inverse. The orbit count in the proof of Corollary~\ref{cor:sharp},
restricted to these representatives, now gives
$c_r^0\log N+O_r(1)$ such orders, as required.
\end{proof}

\subsection{Extremal graphs with at most one missing cross edge}

The next two families illustrate the role of the missing cross
edges in Proposition~\ref{prop:realise}. Put $a_0=2r+1$ and, for
an admissible $b$, write $a=n-b$, $c=c_b$ and $L=L_b$.
\begin{corollary}\label{cor:rigid-pell}
For $h\in\{0,1\}$ define $X,n$ by
\[
 X+n\sqrt{D_0}
 =\big(a_0+(k+1)h+\sqrt{D_0}\big)
   \big(a_0+2\sqrt{D_0}\big)^{2i},\qquad i=1,2,\ldots .
\]
For sufficiently large $i$, $f(n,r)=t_n$ and there is a unique
admissible size $b=(X-1-(k+1)h)/(2r)$. For $h=0$ every extremal
graph is a complete join of an independent $a$-set and a
$(c-a)$-regular graph on $b$ vertices. For $h=1$ there are exactly
two possibilities for the degrees and cross edges. Either all cross
edges are present and one vertex of $B$ has degree $c-1$, the others
having degree $c$, or exactly one cross edge is missing and all
vertices of $B$ have degree $c$. Both possibilities occur.
\end{corollary}

\begin{proof}
The square of $a_0+2\sqrt{D_0}$ equals $1+8D_0+4a_0\sqrt{D_0}$, so $n$ is odd
and $X\equiv a_0+(k+1)h\pmod{D_0}$. The norm is
$(a_0+(k+1)h)^2-D_0>0$ and is independent of $i$.
Hence $X-n\sqrt{D_0}=O(1/n)$ from above. Thus eventually $X=X_n$ and
$t_n-yn=O(1/n)$. Put $d=1+(k+1)h$. We have
\[
 a_0 X\equiv d\pmod{D_0},\qquad
 X^2-4D_0m_n=\big(a_0+(k+1)h\big)^2-4D_0=d^2+2D_0h .
\]
Since $d+h<D_0/2$, this last quantity is less than $(D_0-d)^2$.
In the residue class of~\eqref{eq:test} the values of $2rb-X$
run through $-d+D_0\mathbb Z$. Hence only $-d$ works, giving the
claimed $b$ and $U_n=t_n$. Finally
\[
 2D_0L=X^2-4D_0m_n-(2rb-X)^2=2D_0h .
\]
As $\tau_n=O_r(1/n)$, we have $E_n<0$ by~\eqref{eq:threshold}.
Theorem~\ref{thm:rigid} and Proposition~\ref{prop:realise} now apply.
If $L=0$, both terms of~\eqref{eq:rigid-budget}
vanish. If $L=1$, either $M=0$ with one unit of degree deficit,
or $M=1$ with no deficit. Both choices obey the realisation
conditions, since $c-a=(\gamma+o(1))n\ge1$.
\end{proof}

\section{Concluding remarks}

For four-cycles at odd orders, Theorem~\ref{thm:even} gives a
characterisation in terms of the maximum degree and the graph
induced by the vertices of that degree. For four-cycles at even orders and for
longer even cycles, it would be interesting to describe all graphs
attaining $kn+2$. In particular, which degree sequences can occur?

For odd $r\ge5$, Theorem~\ref{thm:rigid} separates two remaining
classification problems. When $E_n\ge0$, we have $f(n,r)=t_n$ and
Section~\ref{sec:obstruction} constructs extremal graphs outside the
family in Proposition~\ref{prop:realise}. Can one describe all such
graphs? At orders with $f(n,r)=t_n+1$, no graph satisfies
Theorem~\ref{thm:rigid}\textup{(i)}. Which graphs attain this larger
value?

Finally, the original degree guarantee of Caccetta, Erd\H{o}s and
Vijayan holds simultaneously for an interval of lengths growing
linearly with $n$. Our proofs fix the length before letting $n$ tend
to infinity. How fast can $R(n)$ grow if the conclusions of
Theorems~\ref{thm:even} and~\ref{main} are to hold simultaneously
for $4\le r\le R(n)$?

\appendix
\section{The constant in the count of exceptional orders}\label{app:count}

We give a finite sum for~\eqref{eq:exception-constant} that also
yields its behaviour as $r$ increases. In this appendix put
$D=D_0=r(r+1)$, $A=2r+1$, $\lambda=A+2\sqrt D$ and $\eta=\lambda^2$.
For nonnegative integers $z$ write $\epsilon_z=z\bmod 2$ and put
\[
 B_z=\min_{j\in\mathbb Z_{\ge1}}\left(Dj+\frac{z^2+4-\epsilon_z}{j}\right).
\]
Then
\begin{equation}\label{eq:sumcount}
 c_r\log\eta=|\mathcal R_r|=\frac D2+1+
 \sum_{z=1}^{D+8}\left(2\left\lceil B_z/2\right\rceil-Az-1\right)_+ .
\end{equation}

Indeed, for $\xi=X+n\sqrt D$ in the definition of $\mathcal R_r$,
write $\xi/\lambda=u+v\sqrt D$. This is an invertible integer change
of coordinates since $\lambda^{-1}=A-2\sqrt D$. It gives
\[
 u^2-Dv^2=H,\qquad u\equiv AX\pmod D,\qquad v\equiv n\pmod2 .
\]
The interval for $\xi$ becomes
$\sqrt H/\lambda\le u+v\sqrt D<\lambda\sqrt H$.
Writing $w=u+v\sqrt D$, its conjugate is $H/w$, so
$2v\sqrt D=w-H/w$. Since $\lambda-\lambda^{-1}=4\sqrt D$,
the endpoint values give $-2\sqrt H\le v<2\sqrt H$.
Conversely, when $u>0$ and $H>0$, these inequalities recover the
interval since $x-H/x$ increases for $x>0$. With $z=|v|$ we get
$z^2\le4H<D^2+16D$. Using $A^2=4D+1$, the lower restriction on $u$
is $2u\ge Az$ for $v<0$ and $2u>Az$ for $v\ge0$. These restrictions
already imply $u>0$ and $H>0$.

The upper restriction in~\eqref{eq:orbit-test} is equivalent to
\[
              u^2-Dz^2 < (u-Dj)^2+D(4-\epsilon_z)
              \qquad(j\in\mathbb Z).
\]
It is automatic for $j\le0$ and otherwise amounts to $2u<B_z$.
For $z=0$ we have $B_0=D+4$ and $0<2u<D+4$, giving $D/2+1$
choices. For $z>0$ the two signs of
$v$ give lower endpoints $\lceil Az/2\rceil$ and
$\lfloor Az/2\rfloor+1$, and both upper endpoints are
$\lceil B_z/2\rceil-1$. The lower endpoints coincide or differ by one, so the total is
the positive part of the sum of the two interval counts. This
gives~\eqref{eq:sumcount}.
The smallest minimiser in $B_z$ is the least $j\ge1$ with
$Dj(j+1)\ge z^2+4-\epsilon_z$, by taking successive differences.
For $r=5$ the calculation for positive $z$ is as follows.
\[
\begin{array}{c|rrrrrrr}
\text{minimising }j&1&2&3&4&5&6&7\\ \hline
\text{last }z\text{ in the range}&7&13&18&24&29&35&38\\
\text{contribution}&59&11&5&4&0&1&0
\end{array}
\]
Adding the $16$ choices for $z=0$ gives
\[
                  c_5=\frac{96}{2\log(11+2\sqrt{30})}.
\]

We finish by estimating~\eqref{eq:sumcount} as $r$ tends to infinity
through odd integers. Put $s=\sqrt D$. The terms with $z<s$ contribute
$O(s^3)$ by choosing $j=1$. For $s\le z\le D+8$ put $x=z/s$.
For any $j\ge1$,
\[
 Dj+\frac{z^2+4-\epsilon_z}{j}-Az
 =D\frac{(j-x)^2}{j}+\frac{4-\epsilon_z}{j}-(A-2s)z .
\]
Since $(A-2s)z=z/(A+2s)=O(s)$, the last two terms are uniformly
$O(s)$. Rounding costs at most two, so each summand equals
\[
                 D\min_{j\ge1}\frac{(j-x)^2}{j}+O(s)
\]
with the minimum over integers. Taking the positive part preserves
the error since the main term is nonnegative. For $h=\lfloor x\rfloor$
the minimum is attained at $h$ or $h+1$, by monotonicity on each
side of $x$. It is therefore
$\operatorname{dist}(x,\mathbb Z)^2/h+O(h^{-2})$. On each full
interval $h\le z/s<h+1$ we have
\[
 \sum_{h\le z/s<h+1}\operatorname{dist}(z/s,\mathbb Z)^2
 = s\int_0^1\operatorname{dist}(t,\mathbb Z)^2\,dt+O(1)
 =s/12+O(1)
\]
by the Lipschitz bound on the integrand. The errors sum to
$O(s^3+s^3\sum_{h\ge1}h^{-2}+s^2\log s)=O(s^3)$, including the
last incomplete interval. The respective contributions come from
the $O(s)$ error for each $z$, the replacement of $j$ by $h$ in
the denominator, and the error of the Riemann sums. The main
term is $(s^3/12)\sum_{1\le h<s}1/h$ up to $O(s^3)$.
Consequently
\[
 |\mathcal R_r|=\frac{s^3}{12}\log s+O(s^3),\qquad
 c_r=\frac{r^3}{24}+O\left(\frac{r^3}{\log r}\right),
\]
where we used $\log\eta=2\log r+O(1)$. This estimate concerns the
constants for fixed lengths and gives no uniformity in the threshold
for $n$ in Theorem~\ref{main}.

\paragraph{Data availability.}
No empirical data are used. The proofs and constructions are given
in the article.

\paragraph{Use of AI tools.}
The authors used AI tools to assist in developing proofs, checking
calculations, locating references and preparing the manuscript.
Responsibility for the arguments, references and final text rests
with the authors.

\clearpage
\phantomsection

\end{document}